\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,multirow}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Four-dimensional state sums and the Pin+ eta invariant},
  pdfauthor={Gerald H\"ohn},
  pdfsubject={Version 27}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\TOP}{\mathrm{TOP}}
\newcommand{\Pin}{\operatorname{Pin}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\PL}{\mathrm{PL}}
\newcommand{\rstd}{\sqrt{(2-\sqrt2)/2}}
\newcommand{\Zf}{Z_{\mathrm f}}
\newcommand{\Zb}{Z_{\mathrm b}}
\newcommand{\zc}{z_{\mathrm c}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[State sums and the $\Pin^+$ eta invariant]{Four-dimensional state sums\\
and the $\Pin^+$ eta invariant}
\author{Gerald H\"ohn}
\address{Department of Mathematics, Kansas State University, Manhattan, KS 66506, USA}
\date{3 December 2026, Version 27}

\begin{document}

\begin{abstract}
We identify the $\mathrm{SO}(3)_3$ state-sum invariant $B$ of closed
PL four-manifolds. Assuming the local shadow and kernel identities
of Tata, Kobayashi, Bulmash and Barkeshli, positive gluing pairings
and four exact closed evaluations prove
\[
 B(M)=2^{\chi(M)/2-1}
       \sum_{\xi\in\Pin^+(M)}e^{3\pi i\kappa(M,\xi)/8},
 \qquad [M,\xi]=\kappa(M,\xi)[\RP^4,\xi_+]
       \in\Omega_4^{\Pin^+}\cong\Z/16
\]
for connected $M$, with the empty sum equal to zero.
Stolz's theorem identifies the fermionic bordism character with
the exponential of the reduced analytic eta invariant.
For oriented spin manifolds,
$B(M)=\sqrt{|H^2(M;\F_2)|}(-1)^{\sigma(M)/16}$.
For nonorientable $\Pin^+$ manifolds with fundamental group $C_2$,
$(\chi,B^2)$ classifies homeomorphism types and
$\widehat B=2^{-\chi/2}B$ classifies stable diffeomorphism types.
Every nonorientable stable topological type with $\widehat B\ne0$
has exactly two stable smooth classes, separated by $\widehat B$.
At zero, the unordered bordism-coordinate multiset cannot separate
them; an explicit example distinguishes two classes using the
affine $\Pin^+$ torsor. We apply the results to $25$ census rows,
recording stable smooth class counts and bounds.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

\subsection{The result}
In \cite{Project} we studied a state-sum invariant $B$ of closed PL
four-manifolds, orientable or not. It is the bosonic shadow, at
trivial fermionic background, of the state sum that Tata, Kobayashi,
Bulmash and Barkeshli~\cite{TKBB} associate with a super-modular
category with symmetry. The input here is $\mathrm{SO}(3)_3$,
the even part of $\mathrm{SU}(2)_6$, with its specified
time-reversal data. It was shown in \cite{Project} that $B$ distinguishes Kreck's
homeomorphic manifolds $\RP^4\#\mathrm{K3}$ and
$\RP^4\#11(S^2\times S^2)$ \cite{Kreck}. Here we determine the
invariant on every closed PL four-manifold and relate it to
stable smooth classification.

We first formulate the result in bordism terms. Choose a
$\Pin^+$ structure $\xi_+$ on $\RP^4$ and the corresponding
generator $g=[\RP^4,\xi_+]$ of
$\Omega_4^{\Pin^+}\cong\Z/16$ \cite{ABP,Giambalvo},
\cite[Theorem~5.2]{KT}. Define the bordism coordinate by
\[
 [M,\xi]=\kappa(M,\xi)\,g,\qquad \kappa(M,\xi)\in\Z/16.
\]
The notation $\Pin^+(M)$ denotes tangential structures:
this set is empty if $w_2(TM)\ne0$ and is a torsor for
$H^1(M;\F_2)$ otherwise. Smooth and PL bordism agree in the
dimensions used here; the comparison with TOP bordism is a
different issue. These structures are reviewed in
Sections~\ref{ss:pin}, \ref{ss:smoothing} and~\ref{ss:pin-bordism}.

\begin{theorem}[The bordism formula]
\label{thm:eta}\label{thm:B-bordism}
With the local properties \emph{(T1)--(T5)} of
Section~\ref{ss:fermionisation} as standing input, for every
closed connected PL four-manifold $M$,
\begin{equation}\label{eq:global-bordism}
 B(M)=2^{\chi(M)/2-1}
       \sum_{\xi\in\Pin^+(M)}
       \exp\!\left(\frac{3\pi i}{8}\kappa(M,\xi)\right).
\end{equation}
In particular $B(M)=0$ if $w_2(TM)\ne0$.
\end{theorem}

The theorem is deduced from a statement about the fermionic state
sum of~\cite{TKBB}. For a cocycle $f\in Z^3(K;\F_2)$ on a
triangulation $K$ there is a shadow $\Zb(K,w_1,f)$ with
$B(M)=\Zb(K,w_1,0)$. For a $\Pin^+$ structure $\xi$ put
\begin{equation}\label{eq:intro-Zf}
 \Zf(M,\xi)=|H^2(M;\F_2)|^{-1/2}
 \sum_{[f]\in H^3(M;\F_2)}\Zb(K,w_1,f)\,\zc(K,\xi,f).
\end{equation}
Here $\zc$ is the fermionic kernel constructed from Grassmann
variables and the structure $\xi$, following
\cite{GuWen,GK,Kobayashi,TKBB}. The shadow and kernel have
matching signs under changes of triangulation and background;
their product, and hence $\Zf$, is invariant under these changes.

\begin{theorem}[The fermionic bordism character]\label{thm:bordism}
With the same standing input \emph{(T1)--(T5)}, the state sum $\Zf$ is multiplicative under disjoint union and
invariant under $\Pin^+$ bordism. There is a sign
$\varepsilon\in\{1,-1\}$, independent of $M$ and $\xi$, such that
\begin{equation}\label{eq:fermionic-character}
 \Zf(M,\xi)
 =\exp\!\left(\varepsilon\,\frac{3\pi i}{8}\kappa(M,\xi)\right)
\end{equation}
for every closed PL four-manifold with tangential $\Pin^+$ structure.
\end{theorem}

The sign depends on the conventions for the local data, the kernel
and the choice of $g$; we do not determine it. Translation
$\xi\mapsto\xi+w_1(M)$ negates the bordism coordinate and permutes
the structures. Thus either sign gives the same sum in
\eqref{eq:global-bordism}. The character for a fixed structure and
the sum over all structures are different invariants.

The analytic interpretation is a comparison with a classical
invariant. In Stolz's normalisation, the reduced eta invariant of
the twisted $\Pin^+$ Dirac operator satisfies
$8\eta_+(M,\xi)=\kappa(M,\xi)$, after matching the generator
convention \cite{Stolz}. Consequently:

\begin{corollary}[Analytic comparison]\label{cor:analytic-eta}
With $\eta_+(M,\xi)\in(\tfrac18\Z)/2\Z$ in this normalisation,
\[
 \Zf(M,\xi)=e^{\varepsilon\,3\pi i\eta_+(M,\xi)},
\]
and for every closed connected PL four-manifold,
\begin{equation}\label{eq:global-eta}
 B(M)=2^{\chi(M)/2-1}
       \sum_{\xi\in\Pin^+(M)}e^{3\pi i\eta_+(M,\xi)}.
\end{equation}
\end{corollary}

The comparison concerns the reduced invariant modulo $2\Z$.

\subsection{Context and scope}
\label{sec:history}

Three statements should be kept apart: that a state sum is defined on
nonorientable manifolds, that it has a fermionic refinement depending on
a pin structure, and that the normalised partition function is a bordism
character.

\paragraph{The construction.}
Turaev and Viro already allowed nonorientable three-manifolds
\cite[p.~866]{TV}; systematic unoriented extensions use additional
defect data~\cite{Bhardwaj}. Four-dimensional categorical state sums
go back to Crane and
Yetter~\cite{CY}, and Walker and Wang~\cite{WW} developed the related
lattice Hamiltonians. Gu and Wen~\cite{GuWen} introduced fermionic
lattice constructions with Grassmann variables, Gaiotto and
Kapustin~\cite{GK} identified their spin-structure dependence and the
bosonic shadow with its anomalous higher-form symmetry, and
Kobayashi~\cite{Kobayashi} extended the Grassmann kernel to $\Pin^\pm$
manifolds. Bulmash and Barkeshli~\cite{BB} constructed four-dimensional
symmetry-enriched state sums in which antiunitary symmetries permit
nonorientable manifolds \cite[Section~IV.C]{BB}; compare \cite{BBCJW}
for path integrals on nonorientable three-manifolds.

Tata, Kobayashi, Bulmash and Barkeshli~\cite{TKBB} combined these
ingredients. For a super-modular category with fermionic symmetry data
they define the shadow, the sum over fermionic backgrounds and the
kernel, and establish triangulation invariance. They supply the local
data for $\mathrm{SO}(3)_3$, the surface order studied by Fidkowski,
Chen and Vishwanath~\cite{FCV} under the name $\mathrm{SO}(3)_6$, and
obtain $Z_{\mathrm f}(\RP^4,\xi)=e^{\pm3\cdot2\pi i/16}$. They also
anticipate detection of the Cappell--Shaneson fake projective space by
the fermionic invariant and its shadow \cite[Section~VIII.C]{TKBB}.
Thus the invariant and the proposed exotic-detection mechanism predate
the present work. A rigorous proof of invertibility and bordism
invariance is left open in \cite[Sections~VII.B and~IX]{TKBB}.

\paragraph{The expected answer.}
In the bordism description of fermionic invertible phases with
$T^2=(-1)^F$ \cite{KTTW,FH,Witten}, the relevant character group in
dimension four is the Pontryagin dual of
$\Omega_4^{\Pin^+}\cong\Z/16$. The anomaly indicators proposed by Wang and
Levin~\cite{WL}, with derivations by Tachikawa and
Yonekura~\cite{TY1,TY2}, connect the categorical data to the value on a
generating manifold. Debray, Ye and Yu~\cite{DYY} give a mathematical
formulation of bosonisation and of such indicators; the
bordism-invariance conclusion in their Corollary~3.55 assumes their
Conjectures~3.36 and~3.48. Theorem~\ref{thm:bordism} proves bordism
invariance for $\mathrm{SO}(3)_3$ by a handle argument under the local
input \emph{(T1)--(T5)}. It is not an existence or invertibility theorem for
general super-modular categories.

\paragraph{Stable diffeomorphism.}
Reutter proved that semisimple oriented four-dimensional field theories
are invariant under $S^2\times S^2$-stable diffeomorphism and hence
cannot distinguish orientation-preservingly homeomorphic closed
oriented four-manifolds
\cite[Theorem~A and Corollary~B]{Reutter}. Reutter and Schommer-Pries
extended the stability theorem to a large class of tangential
structures \cite[Theorem~5.23]{RSP}. For connected closed
four-manifolds with finite fundamental group, their type-$1$
finite path integral theories distinguish precisely the stable
diffeomorphism classes \cite[Theorem~1.1]{RSP}; the unoriented examples
include $\RP^4$ and the Cappell--Shaneson manifold
\cite[Corollary~6.11]{RSP}. Their introduction credits an earlier example of Debray and notes
that a version also appears in~\cite{TKBB}. Their convention uses
the same number of stabilising summands on both sides. Removing the Euler factor permits different numbers of stabilisations
in Section~\ref{sec:stable-B}; here one specific categorical state sum
is identified on every closed PL four-manifold.

\subsection{Method}
A five-dimensional bordism is built from handles, and a handle of
index $k$ replaces a piece $S^{k-1}\times D^{5-k}$ of the boundary by
$D^k\times S^{4-k}$. We show that each replacement preserves
$\Zf$. If a triangulated manifold is cut along a three-manifold
$Y$ on which the backgrounds vanish, its pieces define vectors in
the space of functions on the labellings of $Y$, and gluing gives
their standard positive Hermitian pairing
(Lemma~\ref{hp:lem:positive}).

For $Y=S^1\times S^2$, let $u_0,u_1$ be the vectors of
$S^1\times D^3$ with its two relative backgrounds, and let $v$ be
the vector of $D^2\times S^2$. Their Gram matrix is
\[
 \begin{pmatrix}1&0&1\\0&1&s\\1&s&2\end{pmatrix},
 \qquad s\in\{1,-1\}.
\]
Gauge invariance identifies $s$ with the fermionic kernel of the
extending spin structure. Positivity therefore gives
\begin{equation}\label{eq:intro-relation}
 u_0+s\,u_1=v.
\end{equation}
The same sign occurs in the fermionised sum, so its value is not
needed. Averaging over relative cohomology classes supplies the
same normalisation for the two fillings and proves two-handle
invariance. A second Gram argument compares the neutral
$S^3$ cylinder with two ball caps and gives $P_0=cc^\dagger$
(Lemma~\ref{hp:lem:neutral}), proving one-handle invariance.
Linear relations forced by positive gluing pairings also occur
in the work of Freedman, Kitaev, Nayak, Slingerland, Walker
and Wang~\cite{FKNSWW}.

The closed numerical inputs to the handle proof are
\[
 B(S^4)=1,\qquad B(S^1\times S^3)=1,\qquad
 B(S^2\times S^2)=2.
\]
They are obtained independently from exact closed contractions.
The fourth value $B(\RP^4)=2/D$, where $D=2\sqrt{2+\sqrt2}$,
determines the resulting character: if
$z=\Zf(\RP^4,\xi)$, then
$z+z^{-1}=\sqrt2\,B(\RP^4)$ and hence $z=e^{\pm3\pi i/8}$.

\paragraph{Inputs and scope.}
The proof of Theorems~\ref{thm:B-bordism} and~\ref{thm:bordism} uses
three kinds of input:
\begin{enumerate}[label=(\roman*)]
\item \emph{Local.} Properties \emph{(T1)--(T5)} of the shadow and
kernel from~\cite{TKBB}, for all fermionic backgrounds; and from
\cite{Project} the category data, neutral PL invariance, including
the generalised triangulations used in computations, and the
triangulation of $\RP^4$.
\item \emph{Computational.} The four exact closed values above.
\item \emph{Bordism.} The group $\Omega_4^{\Pin^+}\cong\Z/16$
with generator $\RP^4$.
\end{enumerate}
The handle proof and character determination use no analytic
input. Corollary~\ref{cor:analytic-eta} subsequently compares the
character with Stolz's invariant, permitting the use of published
eta values for reference models. The spin formula additionally
uses Rokhlin's theorem and the spin-to-pin bordism map.
The classification results use the cited theorems of Stolz,
Hambleton--Kreck--Teichner, Debray and Kasprowski--Powell; for
general fundamental groups the comparison retains the normal
$1$-type, not merely the ordinary $\Pin^+$ bordism class.

We prove a character on closed structured manifolds; a full
invertible field theory, with state spaces and cobordism maps,
is not constructed here. Appendix~\ref{sec:reproduction} separates
the four closed proof inputs from independent handle checks and
the census application data in the supplement~\cite{ExactSupplement}.

\subsection{Consequences}
For an oriented spin manifold all structures have
$\kappa=8(\sigma/16)\pmod{16}$, by the spin-to-pin bordism map,
and \eqref{eq:global-bordism} becomes
\[
 B(M)=2^{b_2(M)/2}\,(-1)^{\sigma(M)/16}
\]
(Corollary~\ref{cor:spin-state}); its sign records the signature
modulo $32$. Fourier inversion also determines the shadow for every
fermionic background on an oriented manifold
(Corollary~\ref{cor:oriented-background}). In particular
$B(\mathrm{K3})=-2^{11}$, whereas $B(11(S^2\times S^2))=2^{11}$, and
with $B(\RP^4)=2/D$ and the multiplicativity of $B$ under connected
sums,
\[
 B(\RP^4\#\mathrm{K3})=-\frac{2^{12}}{D},\qquad
 B(\RP^4\#11(S^2\times S^2))=\frac{2^{12}}{D}.
\]
Thus the state sum separates Kreck's pair by the sign
$(-1)^{\sigma/16}$. This gives the values asked for in
\cite[Section~11]{Project}: the value of $B$ on the
triangulation of the K3 surface used there is $-2^{11}$, and
$B=-2/D$ on the fake projective space of Cappell and Shaneson.

The values of $B$ lie in $\Q(D)$, the real subfield of the sixteenth
cyclotomic field, and generate it. More precisely,
$B(M)\in D^{\chi(M)}\Q(\sqrt2)$
(Corollary~\ref{ss:value-field}). The normalisation
$\widehat B(M)=2^{-\chi(M)/2}B(M)$ is unchanged by connected sum with
$S^2\times S^2$. For nonorientable manifolds with fundamental group
of order two and $w_2=0$, it is $\cos(3\pi\kappa(M,\xi)/8)$.
Stolz's stable classification~\cite{Stolz} and the topological
classification of Hambleton, Kreck and Teichner~\cite{HKT} imply that
$\widehat B$ classifies stable diffeomorphism types and $(\chi,B^2)$
classifies homeomorphism types in this class
(Corollaries~\ref{cor:c2-cosine} and~\ref{cor:all-c2-square}).

For arbitrary homeomorphic closed connected PL four-manifolds $M,N$,
we obtain $B(N)=\pm B(M)$ from the smooth-to-topological bordism
comparison of Kasprowski and Powell~\cite{KasprowskiPowell}.
If $B(M)\ne0$, equality holds exactly when the two PL structures are
stably diffeomorphic (Corollary~\ref{cor:topological-sign}).
Thus $B^2$ is a homeomorphism invariant in general. The normalised
$\widehat B$ is invariant under stable diffeomorphism, and
$\widehat B^2$ under stable homeomorphism. These statements concern
stabilisation by possibly different numbers of $S^2\times S^2$
summands; compare the results on semisimple field theories
\cite{Reutter,RSP}.

For a smooth reference manifold $X$, let $s_{\mathrm{st}}(X)$ count
the unmarked stable smooth classes over its stable TOP type, as in
Definition~\ref{def:stable-smooth-fibre}. If $X$ is nonorientable
and $\widehat B(X)\ne0$, then $s_{\mathrm{st}}(X)=2$, with
classes represented by $X$ and $X\#\mathrm{K3}$ and distinguished
by their opposite $\widehat B$-values
(Theorem~\ref{thm:stable-exactly-two}). At zero, either one or
two classes can occur. For manifolds admitting $\Pin^+$ structures,
Lemma~\ref{lem:zero-bordism-multiset} shows that the complete unordered
bordism-coordinate multiset is invariant under addition of $8$
if and only if $\widehat B=0$. Thus it never separates the two
classes when both occur at zero.
Proposition~\ref{prop:pin-zero-two} constructs a tangential $\Pin^+$ example with
$\pi_1=(C_2)^5$ and two classes whose complete unordered bordism-coordinate
multisets agree; the bordism function together with the affine structure of
the $\Pin^+$ torsor distinguishes them.

\subsection{Organisation}
Section~\ref{ss:section} recalls the state sums and their properties,
and $\Pin^+$ structures.
Section~\ref{sec:local-handles} contains the gluing formula and the
relation \eqref{eq:intro-relation}, and Section~\ref{sec:bordism} the
proof of bordism invariance. Section~\ref{sec:eta} determines the
bordism character and proves the analytic comparison. Section~\ref{sec:consequences}
gives the consequences and evaluations. Section~\ref{sec:stable-B}
defines the stable smooth fibre over a stable TOP type, proves the
exact-two theorem at nonzero $\widehat B$, and gives examples for
all possible cases, including both behaviours at zero.
Appendix~\ref{sec:computation} locates the supplemental cap and
cylinder calculations, Appendix~\ref{ss:galois} describes the coefficient
fields, and Appendix~\ref{sec:reproduction} indexes the computations.
Appendix~\ref{sec:census-application} gives the classical profiles,
exact state sums, eta phase multisets and stable smooth class counts
for the $25$ rows of the nonorientable census report. Its proposed smooth
models are attributed background, not inputs to the conclusions.

\subsection{Notation}
Manifolds are compact and PL unless stated otherwise, and closed
manifolds in formulas for $B$ are connected unless a
disjoint union is explicitly displayed. Both state sums extend to
disconnected manifolds by multiplicativity. We write $C_2=\Z/2$ and
$b_j(M)=\dim_{\F_2}H^j(M;\F_2)$, the mod-two Betti numbers.
Put $H=S^2\times S^2$. Throughout, stable diffeomorphism and stable
homeomorphism allow different numbers of $H$ summands: the relation
$M\sim_{\mathrm{stCAT}}N$ means that
$M\#rH\cong_{\mathrm{CAT}}N\#sH$ for some $r,s\ge0$, with
$\mathrm{CAT}\in\{\mathrm{Diff},\mathrm{TOP}\}$. If the original
Euler characteristics agree, necessarily $r=s$. The fibre over a
fixed stable TOP type is defined in Section~\ref{sec:stable-B}.
Square roots of positive real numbers are positive. Equation numbers of~\cite{TKBB} refer to
the PDF of version~2 of the arXiv preprint; its local-tensor
Eq.~(96) is cited as Eq.~(97) in~\cite{Project}.
References to numbered results in~\cite{DebrayStable} use the
published numbering.
\section{The state sums}
\label{ss:section}

\subsection{The category and the coefficient field}
\label{ss:data}

We use the unitary super-modular category \cite{BGHNPRW}
$\mathrm{SO}(3)_3$, the even part of $\mathrm{SU}(2)_6$, with the
time-reversal symmetry and the conventions
of~\cite[Section~2]{Project}.
A fermion is an invertible simple object $\psi$ with
$\psi\otimes\psi\cong\mathbf1$ and twist $\theta_\psi=-1$.
It is transparent if its double braiding with every object is
the identity. A unitary braided fusion category is
\emph{super-modular} when its M\"uger centre, the subcategory of
transparent objects, is the symmetric category $\mathrm{sVec}$
generated by $\mathbf1$ and a fermion \cite{BGHNPRW}.
Here $\mathrm{SU}(2)_6$ is the modular parent, while its even
full subcategory is the centralizer of the fermion and has
centre $\mathrm{sVec}$. It is this super-modular subcategory
that supplies the state-sum labels.

The simple objects are labelled by
$\mathcal L=\{0,2,4,6\}$, and the fusion rules are multiplicity free:
\[
 N_{ab}^{c}=1\quad\Longleftrightarrow\quad
 |a-b|\le c\le\min(a+b,12-a-b),\qquad a,b,c\in\mathcal L.
\]
All labels are self-dual. The transparent fermion is $\psi=6$, and
$\psi\otimes a=6-a$. Put
\begin{equation}\label{ss:field}
 u=\sqrt{1+\sqrt2}>0,\qquad D=2\sqrt{2+\sqrt2}>0,
 \qquad \mathbb E=\mathbb Q(u,i),\quad
 \mathbb L=\mathbb Q(u,D,i).
\end{equation}
The dimension vector is $(d_0,d_2,d_4,d_6)=(1,u^2,u^2,1)$, so
$D^2=\sum_a d_a^2=4+4u^2$ and $u^4=2u^2+1$.
The $F$- and $R$-symbols lie in $\mathbb E$, and $D$ enters through
the normalisation of the state sum. We regard $\mathbb L$ as a
subfield of $\mathbb C$ by the choice of roots in \eqref{ss:field};
complex conjugation fixes $u$ and $D$. The fields $\mathbb E$,
$\mathbb L$ and $\mathbb Q(D)$ are described in
Appendix~\ref{ss:galois}.

The unoriented construction requires additional coherent symmetry
data: an antiunitary action on fusion spaces, tensorators $U_T$,
and phases $\eta_a(T,T)$ comparing successive symmetry actions
\cite[Section~V]{TKBB}. These categorical phases are distinct
from the analytic invariant $\eta_+(M,\xi)$.
The existence of a fermion alone does not specify this data.
For the chosen model, time reversal $T$ fixes $0$ and $6$
and interchanges $2$ and $4$.
The $F$- and $R$-symbols and the symmetry data $U_T$ and $\eta$ are
given in~\cite[Section~2]{Project} and, in machine-readable form,
in~\cite{ExactSupplement}. They satisfy the pentagon, hexagon,
unitarity and symmetry-coherence identities
\cite[Appendix~A]{Project}. In particular,
\[
 U_T(\psi,\psi;0)=1,\qquad \eta_\psi(T,T)=-1.
\]
Thus the fermionic extension class is
$\omega_2=t^2\in H^2(BC_2;\F_2)$, where $t$ is the degree-one
generator. It encodes the physical relation $T^2=(-1)^F$.
In the fermionisation conventions of \cite{TKBB}, the
cohomological obstruction to the corresponding twisted spin
structure is
\[
 w_2(TM)+w_1(TM)^2+A^*\omega_2.
\]
We use the orientation background $[A]=w_1(TM)$, so that
$A^*\omega_2=w_1(TM)^2$. The last two terms cancel and the
obstruction is $w_2(TM)$. This gives a tangential $\Pin^+$
structure \cite[Section~III and Appendix~C]{TKBB}.
This cancellation is in cohomology; the local construction specifies
the cochain representative and its trivialisation.

\subsection{The shadow with a fermionic background}
\label{ss:shadow}

Let $K$ be a branched triangulation of a closed PL four-manifold $M$.
Choose vertex orientation frames, the resulting flat cocycle
$A\in Z^1(K;\mathbb F_2)$ representing $w_1(TM)$, and compatible
pentachoron signs $\epsilon_\sigma$, as
in~\cite[Section~3.2]{Project}. A fermionic background is a cocycle
$f\in Z^3(K;\mathbb F_2)$: its five values on the facets of each
pentachoron have even sum, and its dual describes the inserted
fermion lines.
These backgrounds have different roles. The class of $A$ is fixed
by the orientation line of $M$ and governs the antiunitary gluing
of local data; it is not an independent gauge field summed over
here. The cocycle $f$ specifies inserted fermion lines and will
be summed over in the fermionic state sum.
The orientation double cover classified by $w_1$ should also be
distinguished from the universal cover used in
Section~\ref{sec:stable-B}. All these cochains have $\F_2$
coefficients, so the mod-two fundamental class and Poincar\'e
duality are available without an orientation.

Write $N_j$ for the number of $j$-simplices. The shadow is
\begin{equation}\label{ss:Zb}
 Z_{\mathrm b}(K,A,f)=D^{\,2(N_0-N_1)-\chi(M)}
 \sum_{a,\widehat b}
 \frac{\prod_{t\in K_2}d_{a_t}}{\prod_{\tau\in K_3}d_{\widehat b_\tau}}
 \prod_{\sigma\in K_4}
 Z_{\mathrm b,\sigma}^{\epsilon_\sigma}(a,\widehat b;A,f).
\end{equation}
Triangle labels and tetrahedron channels range over $\mathcal L$, and
inadmissible terms are zero. The local coefficient
$Z^{+}_{\mathrm b,\sigma}$ is the evaluation \cite[Eq.~(96)]{TKBB} of
the diagram in \cite[Fig.~10]{TKBB}, which includes the normalisation
(95) there. For a negatively oriented pentachoron
$Z_{\mathrm b,\sigma}^{-}=\overline{Z_{\mathrm b,\sigma}^{+}}$ by (97),
and the power of $D$ in \eqref{ss:Zb} is the normalisation (98). For
$f=0$ the coefficient is written out in \cite[Eq.~(3.2)]{Project}; see
also \cite[Remark~3.1]{Project}.

For $f\ne0$ the convention for the tetrahedron channels matters. With
labels expressed in the frames of their last vertices, the channel
$\widehat b_{ijkl}$ of \cite[Eq.~(96)]{TKBB} satisfies
\begin{equation}\label{ss:channels}
 N_{a_{ijl},a_{jkl}}^{\widehat b_{ijkl}}=1,
 \qquad
 N_{a_{ikl},T^{A_{kl}}a_{ijk}}^{\psi^{f_{ijkl}}\widehat b_{ijkl}}=1.
\end{equation}
The text preceding \cite[Eq.~(95)]{TKBB} uses
$b_{ijkl}=\psi^{f_{ijkl}}\widehat b_{ijkl}$ instead. The two are
related by a bijection of the channels which preserves $d_b$.
They agree where $f=0$. We use $\widehat b$.

The invariant of~\cite{Project} is the specialisation at $f=0$,
\begin{equation}\label{ss:B}
 B(M)=Z_{\mathrm b}(K,A,0)\in\mathbb L.
\end{equation}
Its definition involves no $\Pin^+$ structure. For $f\ne0$ the shadow
depends on the triangulation and on the representative $f$ through
the signs described next.

\subsection{Pachner moves and gauge transformations}
\label{ss:local}

We use the Pachner and gauge identities of
\cite[Section~VI.B and Appendices~E,~G]{TKBB} for the data above.
They are identities between local tensors and hold for all labels on
the boundary of the region in which the triangulation or the
background is changed. Under a change of triangulation with
backgrounds $\widetilde A$, $\widetilde f$ on the trace
$W=M\times I$, the shadow is multiplied by
\begin{equation}\label{ss:anomaly}
 (-1)^{\int_W\bigl(\operatorname{Sq}^{2}\widetilde f
                  +\widetilde f\smile\widetilde A^*\omega_2\bigr)},
\end{equation}
and for a fixed triangulation, branching and $A$ the gauge formula
\cite[Eq.~(100)]{TKBB} reads
\begin{align}
 Z_{\mathrm b}(K,A,f+\delta\lambda)
 &=(-1)^{\int_M\Theta(f,\lambda,A)}Z_{\mathrm b}(K,A,f),
 \label{ss:gauge}\\
 \Theta(f,\lambda,A)
 &=f\smile_1\lambda+\lambda\smile_1f
   +\lambda\smile_1\delta\lambda
   +\lambda\smile\lambda+\lambda\smile A^*\omega_2,
 \nonumber
\end{align}
for $\lambda\in C^2(K;\mathbb F_2)$. Here $\smile_1$ is Steenrod's
cup-one product~\cite{Steenrod}, and all integrals are taken modulo
two.

For $f=0$ the sign \eqref{ss:anomaly} is trivial. In this case the
Pachner identities are proved in \cite[Sections~4--6]{Project} from
fifteen isometry identities for a single pentachoron and one closed
contraction, verified in exact arithmetic.

\subsection{\texorpdfstring{$\Pin^+$}{Pin+} structures}
\label{ss:pin}

Let $C_n^{\pm}$ be the Clifford algebra of $\R^n$ in which
$v\cdot v=\pm|v|^2$, and let $\Pin^{\pm}(n)\subset C_n^{\pm}$ be the
group generated by the unit vectors. Sending a unit vector to the
reflection in its orthogonal hyperplane defines a two-fold covering
$\Pin^{\pm}(n)\to O(n)$ \cite{ABS,KT}. Over $SO(n)$ both coverings are
$\Spin(n)$. The two preimages of a reflection have square $1$ in
$\Pin^+(n)$ and square $-1$ in $\Pin^-(n)$.

A $\Pin^{\pm}$ structure on a Euclidean vector bundle $E$ of rank $n$
is a principal $\Pin^{\pm}(n)$-bundle $P$ together with an
isomorphism $P\times_{\Pin^{\pm}(n)}\R^n\cong E$. A $\Pin^+$ structure
exists if and only if $w_2(E)=0$, and a $\Pin^-$ structure if and
only if $w_2(E)+w_1(E)^2=0$ \cite[Lemma~1.3]{KT}. In both cases the
isomorphism classes of structures form a torsor for the first
cohomology group of the base with coefficients in $\F_2$.
Thus subtraction of two structures is a cohomology class,
but no preferred zero structure is present. In terms of
classifying spaces, a structure is a lift of the classifying
map of $E$ through $B\Pin^\pm\to BO$; the obstruction and
torsor statements are the corresponding lifting theory.
Equivalently, a $\Pin^+$ structure on $E$ is a spin structure on
$E\oplus3\det E$, and a $\Pin^-$ structure is a spin structure on
$E\oplus\det E$ \cite[Lemma~1.7]{KT}. On an oriented bundle both are
spin structures.

A $\Pin^+$ structure on a manifold $M$ is a $\Pin^+$ structure on its
tangent bundle. It exists precisely when $w_2(TM)=0$, and the
structures then form a torsor for $H^1(M;\F_2)$. The stable normal
bundle has $w_2(\nu M)=w_2(TM)+w_1(TM)^2$, so that $\Pin^+$ structures
on $TM$ correspond to $\Pin^-$ structures on $\nu M$
\cite[Lemma~1.3]{KT}, and to the normal $(w_2+w_1^2)$-structures used
in~\cite[Corollary~6.5]{Stolz}. For example,
$w(T\RP^4)=(1+a)^5=1+a+a^4$ for the generator $a$ of
$H^1(\RP^4;\F_2)$, so that $\RP^4$ has two $\Pin^+$ structures and no
$\Pin^-$ structure.

A $\Pin^+$ structure on a manifold with boundary induces one on the
boundary, by means of a normal vector field, and $\Omega_n^{\Pin^+}$
denotes the bordism group of closed $n$-manifolds with $\Pin^+$
structure. In the conventions of \cite[Section~III, Eq.~(18)]{TKBB},
a structure is represented by a cellular one-cochain $\xi$ on the
dual cellulation $K^\vee$, whose coboundary is the prescribed
characteristic two-cocycle representing $w_2(TM)$ in the present
case. Two representatives are equivalent if they differ by a
coboundary. The correspondence with $\Pin^+$ structures is natural
under changes of triangulation and PL homeomorphisms; see
\cite[Appendix~C]{TKBB}.

The second Wu class of $M$ is $v_2=w_2+w_1^2$ \cite[\S11]{MS}, so
that for every $x\in H^2(M;\F_2)$
\[
 \langle x^2,[M]_2\rangle
   =\langle x(w_2+w_1^2),[M]_2\rangle.
\]

\subsection{The fermionic state sum}
\label{ss:fermionisation}

For a $\Pin^+$ structure $\xi$, the fermionic kernel is
\begin{equation}\label{ss:kernel-factor}
 z_{\mathrm c}(K,\xi,f)
 =\sigma(K,f)(-1)^{\xi(f^\vee)}\in\{\pm1,\pm i\},
\end{equation}
where $f^\vee$ is the dual one-cycle and $\sigma$ is the Grassmann
integral of \cite[Section~IV, Eqs.~(19), (28), (31)]{TKBB}; see also
\cite{GuWen,GK,Kobayashi}. This is a finite combinatorial
construction: the Grassmann variables encode fermionic signs,
and $\xi$ supplies the structure-dependent correction.
It uses neither a metric nor a Dirac operator.
Under a change of triangulation or of the
representative $f$, the kernel acquires the same signs
\eqref{ss:anomaly} and \eqref{ss:gauge} as the shadow. Thus
$Z_{\mathrm b}z_{\mathrm c}$ is unchanged. In particular,
\begin{equation}\label{ss:kernel-shift}
 z_{\mathrm c}(K,\xi,0)=1,\qquad
 z_{\mathrm c}(K,\xi+\alpha,f)
 =(-1)^{\langle\alpha\smile[f],[M]_2\rangle}
   z_{\mathrm c}(K,\xi,f)
\end{equation}
for $\alpha\in H^1(M;\mathbb F_2)$. Define
\begin{equation}\label{ss:Zf}
 Z_{\mathrm f}(M,\xi)=\frac{1}{\sqrt{|H^2(M;\mathbb F_2)|}}
 \sum_{[f]\in H^3(M;\mathbb F_2)}
 Z_{\mathrm b}(K,A,f)\,z_{\mathrm c}(K,\xi,f).
\end{equation}
The sum has one cocycle representative for each class, and the
summand does not depend on the representative. The factor
$|H^2|^{-1/2}$ is the normalisation \cite[Eq.~(110)]{TKBB}.

Disjoint unions separate all labels, backgrounds and Grassmann
variables. The Euler characteristic is additive and the orders of
the cohomology groups multiply, so both $B$ and $\Zf$ are
multiplicative under disjoint union directly from their definitions;
their values on the empty manifold are $1$.

\paragraph{Standing input from \cite{TKBB}.}
\label{ss:local-inputs}
We use the following properties of the local tensors and the kernel:
\begin{enumerate}[label=(T\arabic*)]
\item The decorated Pachner identities hold in every boundary coordinate,
with anomaly \eqref{ss:anomaly}
\cite[Section~VI.B and Appendix~G]{TKBB}.
\item Changing $f$ by a coboundary obeys \eqref{ss:gauge}
\cite[Eq.~(100)]{TKBB}.
\item Reversing a pentachoron's orientation conjugates its tensor,
for every $f$ \cite[Eq.~(97)]{TKBB}.
\item The kernel is \eqref{ss:kernel-factor}; its Pachner and gauge
anomalies cancel those of the shadow
\cite[Section~IV, Eqs.~(19)--(22), (28), (31)]{TKBB}.
\item Transport of the cochains represents pullback of the
$\Pin^+$ structure, and the sum \eqref{ss:Zf} is unchanged under
this transport and retriangulation
\cite[Appendix~C and Section~VII.A, Eq.~(108)]{TKBB}.
\end{enumerate}
These properties are the standing input to
Theorems~\ref{thm:B-bordism} and~\ref{thm:bordism}, including for
$f\ne0$. The supplement tests decorated $3$--$3$ moves on only
$64$ sampled coordinates; this does not replace the general
identities (Appendix~\ref{sec:reproduction}).

\begin{theorem}[PL invariance]
\label{ss:PL}
The number $B(M)$ depends only on the PL homeomorphism type of the
closed four-manifold $M$, and $Z_{\mathrm f}(M,\xi)$ only on the
isomorphism class of the pair $(M,\xi)$. Both are independent of the
triangulation, the branching, the orientation frames, and the
cochain representatives of $w_1$ and $\xi$.
\end{theorem}
\begin{proof}
For $B$ this is \cite[Theorem~3.2]{Project}; the proof there covers
the generalised triangulations used in computations
\cite[Section~6]{Project}. For $Z_{\mathrm f}$, any two
triangulations are related by Pachner moves~\cite{Pachner}, the signs
of $Z_{\mathrm b}$ and $z_{\mathrm c}$ cancel in each summand, and
the classes $[f]$ and the order of $H^2$ do not depend on the
triangulation. This is \cite[Section~VII.A, Eq.~(108)]{TKBB}.
The cochain description is natural under PL homeomorphisms, so the
invariance is that of the pair $(M,\xi)$.
The cellulations with simplex identifications used for the cap and
cylinder are allowed in \cite[Appendix~A.1]{TKBB}; their refinement
and branching comparisons are covered by Appendix~E.2 there. Thus
the background identities apply to these cellulations as well.
\end{proof}

\paragraph{Smooth, PL and TOP structures.}
\label{ss:smoothing}
The classical group $\Omega_4^{\Pin^+}$ is defined using
smooth manifolds. A smooth manifold has a compatible PL
structure, unique up to isomorphism \cite{Whitehead}.
Conversely, the $6$-connectivity of $\PL/O$
\cite{HM,KM,Cerf} gives a compatible smoothing of a PL
four-manifold, unique up to concordance, and allows a
five-dimensional PL bordism to be smoothed relative to
prescribed compatible smoothings of its boundary.
Tangential $\Pin^+$ structures correspond under these
smoothings. Hence the PL bordism group used by the handle
argument agrees with the smooth bordism group in dimension
four. A change of compatible smoothing gives a
$\Pin^+$ bordism, so the later analytic comparison also
defines $\eta_+(M,\xi)$ unambiguously for a PL pair.
Compatible PL triangulations also make $\Zf$ invariant under
diffeomorphisms of structured pairs.

This identification does not extend to TOP bordism.
Distinct smoothings of the same underlying topological
manifold can have different PL bordism data.
The forgetful map to TOP bordism, and the additional
normal data needed for stable classification, enter in
Section~\ref{sec:stable-B}.

\subsection{Vanishing and Fourier inversion}
\label{ss:comparison}

\begin{proposition}[Transparent-fermion vanishing]\label{ss:vanishing}\label{prop:ward}
If $w_2(TM)\ne0$, then $Z_{\mathrm b}(K,A,f)=0$ for every
$f\in Z^3(K;\F_2)$. In particular, $B(M)=0$.
\end{proposition}
\begin{proof}
Let $\lambda$ be a cocycle representing $x\in H^2(M;\F_2)$.
The cup-product identity \cite[Eq.~(A11)]{TKBB} gives
\[
 f\smile_1\lambda+\lambda\smile_1f=\delta(f\smile_2\lambda),
\]
whose integral over $M$ vanishes. Thus \eqref{ss:gauge}, with
$\delta\lambda=0$, gives
\[
 Z_{\mathrm b}(K,A,f)
 =(-1)^{\langle x^2+xw_1^2,[M]_2\rangle}Z_{\mathrm b}(K,A,f).
\]
The Wu formula identifies the exponent with
$\langle xw_2,[M]_2\rangle$. If $w_2\ne0$, Poincar\'e duality
supplies $x$ for which this is $1$, so the shadow is zero.
\end{proof}

When $M$ admits a $\operatorname{Pin}^+$ structure, summing
\eqref{ss:Zf} over the $H^1(M;\mathbb F_2)$-torsor of structures and
using \eqref{ss:kernel-shift} and the perfect pairing
$H^1\times H^3\to\mathbb F_2$ gives
\begin{equation}\label{ss:Fourier}
 B(M)=\frac{\sqrt{|H^2(M;\mathbb F_2)|}}{|H^1(M;\mathbb F_2)|}
       \sum_{\xi\in\operatorname{Pin}^+(M)}Z_{\mathrm f}(M,\xi)
 =2^{\chi(M)/2-1}\sum_{\xi\in\operatorname{Pin}^+(M)}Z_{\mathrm f}(M,\xi).
\end{equation}
The last equality holds for connected $M$, where
$\chi(M)=2-2b_1+b_2$; compare \cite[Eqs.~(113),~(114)]{TKBB}.
This is finite Fourier orthogonality on the torsor of
structures, with character pairing given by
mod-two Poincar\'e duality. The number $B(M)$ forgets the
chosen structure and includes an Euler factor; it is not itself
a bordism invariant of the structured pair $(M,\xi)$.

By \eqref{ss:Fourier} and Proposition~\ref{prop:ward},
Theorem~\ref{thm:eta} follows from Theorem~\ref{thm:bordism}, which
is proved in the next three sections.

\section{Boundary vectors and handle relations}
\label{sec:local-handles}

A handle of index $k$ of a five-dimensional bordism replaces a piece
$S^{k-1}\times D^{5-k}$ of its four-dimensional boundary by
$D^k\times S^{4-k}$. This section establishes the boundary-vector
identities needed for indices one and two. For index one, we compare
the neutral cylinder on $S^3$ with two ball caps and prove that its
charged sectors vanish. For index two, we compare the two fillings
of $S^1\times S^2$. The pieces carry the trivial orientation
background. Their boundary triangulations are fixed, so that the
identities of Section~\ref{ss:local} apply in each boundary
coordinate.

Cohomology groups in this section and the next have coefficients in
$\F_2$, and $b_j$ denotes their dimension. Contractions of local
tensors are carried out in exact arithmetic in
$\mathbb E=\Q(u,i)$; the normalised boundary vectors take values in
$\mathbb L$ and are viewed in $\mathbb C$ through the fixed embedding.

\subsection{Three closed values}
\label{sec:references}

We first record two direct closed contractions, independently of any
open-cylinder identity. The double of a pentachoron is a
triangulation of $S^4$ with $f$-vector $(5,10,10,5,2)$.
Its raw sum, before the power of $D$ in \eqref{ss:Zb}, is
\[
 950272+2293760u^2=(4+4u^2)^6=D^{12}.
\]
The exponent $2(N_0-N_1)-\chi$ is $-12$, giving $B(S^4)=1$.

For the second contraction let $S$ be the double of an ordered
tetrahedron and let $C=S\times[0,1]$ have its staircase
triangulation. Doubling $C$ along both boundary spheres gives
$S^1\times S^3$ by construction. This closed triangulation has
$f$-vector $(8,32,48,40,16)$ and exponent $-48$.
Its raw contraction is
\[
 \begin{split}
 &259474993123352403987398656\\
 &\qquad{}+626428047495062946022686720u^2
   =(4+4u^2)^{24}=D^{48}.
 \end{split}
\]
The complete closed network is contracted from its local factors;
no formula for the open tensor of $C$ is used. These calculations
are supplied in \path{reference_checks/} of~\cite{ExactSupplement}
(the cases \texttt{S4} and \texttt{CC}). Consequently
\begin{equation}\label{eq:sphere-values}
 B(S^4)=1,\qquad B(S^1\times S^3)=1.
\end{equation}
The separate two-pentachoron contraction \texttt{S3xS1}, whose
raw value is $384+896u^2=D^6$ and exponent is $-6$, gives the
same second value. The larger product construction above fixes
its PL type directly.

\begin{proposition}\label{cal:product}
$B(S^2\times S^2)=2$.
\end{proposition}
\begin{proof}
Let $X_H$ be the triangulation \texttt{Example4.s2xs2()} of
Regina~\cite{Regina}, obtained by Burke~\cite{Burke} from a
Kirby diagram. Its isomorphism signature
and $f$-vector are
\[
 \texttt{gALAMQaacdcdeeffPbgaVbaaJafbyaJafbva},
 \qquad(f_0,f_1,f_2,f_3,f_4)=(5,6,14,15,6),
\]
and it admits a branching. With compatible orientation frames and
$f=0$, the sum in \eqref{ss:Zb} without the power of $D$ is
\begin{equation}\label{cal:product-raw}
 \sum_{a,b}\frac{\prod_t d_{a_t}}{\prod_\tau d_{b_\tau}}
                 \prod_\sigma Z_\sigma^{\epsilon_\sigma}
 =768+1792u^2=2(4+4u^2)^3=2D^6.
\end{equation}
It was computed in $\mathbb Q(u,i)$ by contracting a network with
$41$ labels; the largest intermediate table has $224$ entries. Since
$2(f_0-f_1)-\chi=2(5-6)-4=-6$, this gives $B(X_H)=2$, as
in~\cite[Section~9]{Project}.

To identify its PL type, double the explicit product
$V_0=\Delta^2\times\partial\Delta^3$ of Section~\ref{ss:pieces}.
This gives a triangulation of $S^2\times S^2$ with $f$-vector
$(12,48,112,120,48)$. The recorded sequence of $354$ elementary PL moves in
\cite{ExactSupplement} reduces it to $X_H$, with each move checked
by Regina. Hence $B(S^2\times S^2)=B(X_H)=2$.
\end{proof}

\subsection{The gluing pairing}
\label{ss:pairing}

Let $Y$ be a closed oriented three-manifold, possibly disconnected,
and fix a cocycle $\beta\in Z^3(Y;\F_2)$. Let $\Lambda(Y,\beta)$
be the finite set of admissible labellings of
the triangles and tetrahedra of $Y$ at $A=0$ and $f|_Y=\beta$, and let
$\langle\ ,\ \rangle$ be the standard Hermitian form on
$\mathbb C^{\Lambda(Y,\beta)}$, antilinear in the first variable.

For a triangulated piece $T$ with boundary $Y$, choose vertex frames
and compatible signs with orientation background $A|_Y=0$.
Such frames are obtained from an orientation of a collar of $Y$;
$T$ itself need not be orientable. When the frames are induced by
an orientation of $T$, we have $A=0$ throughout. For a cocycle $f$ on
$T$ restricting to $\beta$,
let $C_{T,f}(\ell)$ be the sum over interior labels of the product
of the local tensors and interior face weights, with boundary
labelling $\ell$ and with $A$ suppressed from the notation.
Define
\begin{align}
 \Psi_{T,f}(\ell)&=D^{E(T)}\sqrt{\mu_Y(\ell)}\,C_{T,f}(\ell),
 \label{hp:eq:raw}\\
 E(T)&=2(N_0(T)-N_1(T))-(N_0(Y)-N_1(Y))-\chi(T),\nonumber\\
 \mu_Y(\ell)&=\frac{\prod_{t\subset Y}d_{a_t}}
                    {\prod_{\tau\subset Y}d_{\widehat b_\tau}}.\nonumber
\end{align}
This is the normalisation of \cite[Section~4.1]{Project}, with a
background $f$.

\begin{lemma}\label{hp:lem:positive}
\begin{enumerate}[label=(\alph*)]
\item If $T,T'$ are oriented pieces with boundary $Y$, with $A=0$
on both pieces, and
$f|_Y=f'|_Y=\beta$, then
\begin{equation}\label{hp:eq:gluing}
 \langle\Psi_{T,f},\Psi_{T',f'}\rangle
 =\Zb(-T\cup_YT',0,f\cup f').
\end{equation}
\item Let $M=X\cup_YT$, with frames agreeing on $Y$ and
$A|_Y=0$. The pieces may be nonorientable. For cocycles $g,h$
with common restriction $\beta$, the local signs inherited from $M$
give
\[
 \sum_{\ell\in\Lambda(Y,\beta)}
 \Psi_{X,g}(\ell)\Psi_{T,h}(\ell)
 =\Zb(M,A,g\cup h).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The two factors $\sqrt{\mu_Y(\ell)}$ supply the weight of each
triangle and tetrahedron of $Y$ once. Since $\chi(Y)=0$ and
$N_j(M)=N_j(X)+N_j(T)-N_j(Y)$, the two exponents add to the
closed exponent in \eqref{ss:Zb}. This proves (b). In (a), reversing
$T$ conjugates every local tensor by \cite[Eq.~(97)]{TKBB}, while
all dimensions are positive real numbers.
\end{proof}

For a triangulated piece $T$ with a $\Pin^+$ structure $\xi$ and a
cocycle $f$ vanishing on $\partial T$, the Grassmann integral
of~\cite[Section~IV]{TKBB} involves only the interior tetrahedra of
$T$. We denote it by $\zc(T,\xi,f)$; it satisfies $\zc(T,\xi,0)=1$.

\begin{lemma}\label{hp:lem:kernel}
Let $M=T\cup_YT'$ be a closed manifold with a $\Pin^+$ structure
$\xi$, with $A|_Y=0$, and let $f$,
$f'$ be cocycles on $T$, $T'$ vanishing on $Y$. Then
\[
 \zc(M,\xi,f\cup f')=\zc(T,\xi,f)\,\zc(T',\xi,f').
\]
\end{lemma}
\begin{proof}
The Grassmann integral of~\cite[Section~IV]{TKBB} has a pair of
variables for each tetrahedron on which the cocycle is $1$ and a
monomial for each pentachoron. No variables lie on $Y$, each pair
belongs to one of the two pieces, and the monomials have even degree,
since the cocycle is $1$ on an even number of facets of each
pentachoron. Hence the integral is the product of the integrals over
the two pieces. The exponent $\xi((f\cup f')^\vee)$ in
\eqref{ss:kernel-factor} is the sum of the two exponents, since the
dual cycles lie in the interiors of the two pieces.
\end{proof}

\subsection{The neutral cylinder from closed values}
\label{ss:neutral-cylinder}

\begin{lemma}\label{hp:lem:neutral}
Let $S$ be the double of an ordered tetrahedron, $c$ the vector
of its cone, and $P_0$ the neutral boundary tensor of
$C=S\times[0,1]$. Then
\begin{equation}\label{eq:exact-inputs}
 c^\dagger c=1,\qquad P_0=cc^\dagger.
\end{equation}
In particular, $P_0$ is a Hermitian projector of rank one.
\end{lemma}
\begin{proof}
Orient the two cone caps $Q$ so that $Q$ and $C$ have the same
oriented boundary. Regard their tensors as vectors
$p=\Psi_{C,0}$ and $q=\Psi_{Q,0}$ in the single space
$\mathbb C^{\Lambda(\partial C,0)}$.
The positive gluing formula, Lemma~\ref{hp:lem:positive}(a), gives
\[
 \begin{aligned}
 \langle p,p\rangle&=B(S^1\times S^3)=1,\\
 \langle q,p\rangle&=B(S^4)=1,\\
 \langle q,q\rangle&=B(S^4\sqcup S^4)=B(S^4)^2=1.
 \end{aligned}
\]
The last equality uses disjoint-union multiplicativity, which
follows directly from the definition. Hence
$\|p-q\|^2=1+1-2=0$ and $p=q$ in every boundary coordinate.
Under the identification of a tensor on the two boundary spheres
with a matrix, with the lower sphere as input and the upper sphere
as output, the two cone caps give $cc^\dagger$.
Gluing two cones also gives $c^\dagger c=B(S^4)=1$.
The entries lie in $\mathbb L$, so the identities proved in its
fixed complex embedding hold in $\mathbb L$ itself.
\end{proof}

The independent open-cylinder contraction and explicit cap
coordinates are recorded in the supplement~\cite{ExactSupplement};
see Appendix~\ref{sec:computation}. Cauchy--Schwarz also gives
$B(S^1\times S^3)\ge1$, with equality exactly when the neutral
cylinder tensor equals that of the two caps.

\subsection{The charged cylinder vanishes}
\label{ss:charged}

\begin{lemma}\label{hp:lem:charged}
Let $g$ be the nonzero class in $H^3(S^1\times S^3;\F_2)$.
For every cocycle $f$ representing $g$,
\[
 \Zb(S^1\times S^3,0,f)=0.
\]
Consequently, if $C=S^3\times[0,1]$ and $[f]\ne0$ in
$H^3(C;\F_2)$, then $\Psi_{C,f}=0$.
\end{lemma}
\begin{proof}
Write $N=S^1\times S^3$, and let $\alpha$ generate $H^1(N;\F_2)$.
There are exactly two spin structures on $N$, namely $\xi$ and
$\xi+\alpha$. Identify $S^1$ with $\R/\Z$ and $S^3$ with the unit
sphere in $\R^4$. Let $R_t\in SO(4)$ be rotation through $2\pi t$
in the first two coordinate directions. The map
\[
 \phi(t,x)=(t,R_t x)
\]
is an orientation-preserving diffeomorphism of $N$. It fixes the
circle $S^1\times\{p\}$ pointwise, where $p=(0,0,0,1)$.
Along this circle, in the product tangent framing, its derivative
is the loop $\operatorname{diag}(1,R_t|_{T_pS^3})$ in $SO(4)$.
This is a full rotation in one coordinate plane, whose lift to
$\Spin(4)$ starts at $1$ and ends at $-1$. Thus pullback by $\phi$
changes the spin lift around this circle. Since the circle generates
$H_1(N;\F_2)$, we have $\phi^*\xi=\xi+\alpha$.

By Theorem~\ref{ss:PL},
\[
 \Zf(N,\xi)=\Zf(N,\xi+\alpha).
\]
Now $H^2(N;\F_2)=0$, $H^3(N;\F_2)=\{0,g\}$, and
$\langle\alpha\smile g,[N]_2\rangle=1$.
Equations~\eqref{ss:Zf} and~\eqref{ss:kernel-shift}, evaluated on
one fixed triangulation and the chosen representative $f$, therefore give
\[
 0=\Zf(N,\xi)-\Zf(N,\xi+\alpha)
   =2\Zb(N,0,f)\,\zc(N,\xi,f).
\]
The last factor is nonzero, proving the first assertion.

For the second assertion, double $C$ along both boundary components.
The resulting oriented manifold $-C\cup_{\partial C}C$ is
$S^1\times S^3$. The doubled cocycle $F=f\cup f$ represents $g$:
its restriction to an embedded $S^3$ slice is the generator.
By Lemma~\ref{hp:lem:positive},
\[
 \|\Psi_{C,f}\|^2
   =\Zb(-C\cup_{\partial C}C,0,F)=0.
\]
\end{proof}

For the double-tetrahedron sphere used in the explicit contractions,
the nonzero class of $H^3(S^3\times[0,1];\F_2)$ has degree one on
each end. Its tensor is also evaluated in
Appendix~\ref{sec:reproduction}.

\subsection{The two pieces of a two-handle}
\label{ss:pieces}

Let $W=\Delta^2\times\Delta^3$ be the product five-ball with its
staircase triangulation, and put
\[
 U=\partial\Delta^2\times\Delta^3,\quad
 V_0=\Delta^2\times\partial\Delta^3,\quad
 Y=\partial\Delta^2\times\partial\Delta^3.
\]
Thus $U\cong S^1\times D^3$, $V_0\cong D^2\times S^2$,
$Y\cong S^1\times S^2$, and $\partial W=U\cup_YV_0$ is a four-sphere.
The face numbers are
\[
 f(U)=(12,48,72,48,12),\quad
 f(V_0)=(12,48,92,78,24),\quad f(Y)=(12,48,72,36).
\]
The triangulation and the branching of $Y$ are fixed from now on.
The relevant cohomology groups are
\begin{equation}\label{hp:eq:relative}
 H^3(U,Y)=\F_2,\qquad H^3(V_0,Y)=0,
 \qquad H^3(U)=H^3(V_0)=0.
\end{equation}
Let $f_U$ be the cocycle on $U$ which is $1$ on the twelve interior
tetrahedra and $0$ on $Y$. It represents the nonzero class of
$H^3(U,Y)$, and it is a coboundary on $U$.

\begin{lemma}\label{hp:lem:phase}
Let $\xi_b$ be the restriction to $U$ of the spin structure of $W$.
Extend $f_U$ by zero on $V_0$ to a cocycle $f$ on
$\partial W=U\cup_YV_0$, and put
\[
 s:=\Zb(\partial W,0,f).
\]
Then $s\in\{1,-1\}$ and
\[
 \zc(U,\xi_b,f_U)=s.
\]
The structure $\xi_b$ is the spin structure of $S^1\times D^3$
which extends over the two-handle; on its core circle with the
product normal framing, it is the bounding spin structure.
\end{lemma}
\begin{proof}
The ball $W$ is the two-handle with attaching region $U$.
Its unique spin structure induces the bounding structure on
$\partial\Delta^2$, with normal framing constant in the
$\Delta^3$ factor.
Since $H^3(\partial W)=H^3(S^4)=0$, write $f=\delta\lambda$.
The gauge law \eqref{ss:gauge} and $B(S^4)=1$ give $s=\pm1$.
Gauge invariance of the complete summand gives
\[
 \Zb(\partial W,0,f)\zc(\partial W,\xi,f)
 =\Zb(\partial W,0,0)\zc(\partial W,\xi,0)=1.
\]
Thus $\zc(\partial W,\xi,f)=s^{-1}=s$.
The kernel gluing formula, Lemma~\ref{hp:lem:kernel}, identifies
this with $\zc(U,\xi_b,f_U)$ because $f$ vanishes on $V_0$.
\end{proof}

The same conclusion holds for $-U$: the corresponding closed
shadow is the conjugate of $s$, hence again $s$. For the other
spin structure on $U$ the phase is $-s$, by the relative form of
\eqref{ss:kernel-shift} and the perfect pairing
$H^1(U)\times H^3(U,Y)\to\F_2$. That structure does not extend
over the two-handle.

\begin{remark}[The sign in the chosen triangulation]
\label{rem:extending-phase}
The argument below uses only that the two signs agree. In the staircase
triangulation one has in fact $s=1$. Let
$p:W=\Delta^2\times\Delta^3\to\Delta^3$ be the second projection and
$\alpha$ the elementary two-cochain supported on $[012]$. Then
$\lambda=p^*\alpha|_{\partial W}$ satisfies $\delta\lambda=f$, and
naturality of the cup and cup-one products on normalized simplicial
cochains gives
\[
 \lambda\smile\lambda+\lambda\smile_1\delta\lambda
 =\left.p^*(\alpha\smile\alpha+
                     \alpha\smile_1\delta\alpha)\right|_{\partial W}
 =0,
\]
because the cochain on $\Delta^3$ has degree four. Hence $s=1$ by
\eqref{ss:gauge}.
\end{remark}

\subsection{The Gram matrix}

Orient $U$ and $V_0$ as parts of $\partial W$ and put $V=-V_0$, so
that $U$ and $V$ induce the same orientation on their common boundary
$Y$.
Put
\[
 u_0=\Psi_{U,0},\qquad u_1=\Psi_{U,f_U},\qquad v=\Psi_{V,0}.
\]
The glued manifolds are $-U\cup_YU\cong S^1\times S^3$,
$-V\cup_YV\cong S^2\times S^2$ and $-U\cup_YV\cong-S^4$.

\begin{proposition}\label{hp:prop:gram}
With the sign $s$ of Lemma~\ref{hp:lem:phase}, the Gram matrix
of $u_0,u_1,v$ is
\[
 G(u_0,u_1,v)=
 \begin{pmatrix}1&0&1\\0&1&s\\1&s&2\end{pmatrix},
\]
and
\[
 u_0+s\,u_1=v\qquad\text{in }\mathbb C^{\Lambda(Y,0)}.
\]
\end{proposition}
\begin{proof}
Lemma~\ref{hp:lem:positive} identifies the entries with
closed values of $\Zb$.
First, $\langle u_0,u_0\rangle=B(S^1\times S^3)=1$.
The background $0\cup f_U$ on $-U\cup_YU$ represents the
generator of $H^3(S^1\times S^3)$, so
$\langle u_0,u_1\rangle=0$ by Lemma~\ref{hp:lem:charged}.
The background $f_U\cup f_U$ is a coboundary. Its norm is
therefore $\pm B(S^1\times S^3)=\pm1$ by the gauge law;
positivity forces $\langle u_1,u_1\rangle=1$.

Next, $\langle u_0,v\rangle=B(S^4)=1$. The background
$f_U\cup0$ on $-U\cup_YV=-\partial W$ gives
\[
 \langle u_1,v\rangle
 =\Zb(-\partial W,0,f)=\overline{s}=s.
\]
Finally, $\langle v,v\rangle=B(S^2\times S^2)=2$ by
Proposition~\ref{cal:product}. Since $s^2=1$,
\[
 \|u_0+s\,u_1-v\|^2=1+1+2-2-2s^2=0.
\]
Positive definiteness gives the asserted coordinatewise relation.
\end{proof}

Before the last closed value is evaluated, Bessel's inequality
already gives $B(S^2\times S^2)\ge2$: the two vectors $u_0,u_1$
are orthonormal and their inner products with $v$ have absolute
value one. Equality is precisely the relation just proved.

\section{Pin bordism invariance}
\label{sec:bordism}

We deduce that $\Zf$ is invariant under $\Pin^+$ bordism, the first
assertion of Theorem~\ref{thm:bordism}.

We allow intermediate closed levels to be disconnected. A
two-handle affects only the connected component containing its
attaching circle; the other components are unchanged and can be
separated by disjoint-union multiplicativity. Accordingly the
two-handle calculation is made on that connected component.
The one-handle calculation below allows its exterior to be
disconnected and covers both possible types of attachment.

\subsection{Two-handles}
\label{ss:two-handles}

Let $M_U$ be a closed connected four-manifold with a $\Pin^+$
structure, and let a two-handle be attached to $M_U\times[0,1]$ along
a neighbourhood $U\cong S^1\times D^3$ of a circle in
$M_U\times\{1\}$, such that the $\Pin^+$ structure extends over the
handle. Let $X$ be the closure of the complement of $U$; it is
connected, has boundary $Y=S^1\times S^2$, and may be nonorientable.
Give $U$ the triangulation of Section~\ref{ss:pieces}. Its boundary
triangulation extends over $X$ by \cite[Corollary~1]{Armstrong},
giving a triangulation of $M_U$.
The other end of the bordism is $M_V$, where
\[
 M_U=X\cup_YU,\qquad M_V=X\cup_YV.
\]
The $\Pin^+$ structure restricts on $U$ to the structure $\xi_b$ of
Lemma~\ref{hp:lem:phase}; we write $\xi$ for the structures on $M_U$,
$M_V$ and their restrictions.

Choose a cocycle $g$ on $X$ vanishing on $Y$ in each class of
$H^3(X,Y)$. Choose the vertex frames along $Y$ from an orientation
of its collar, compatible with that of $U$, so that $A|_Y=0$. Let $\Psi_{X,g}$ be the boundary
vector \eqref{hp:eq:raw} of $X$, and define a linear form on
$\mathbb C^{\Lambda(Y,0)}$ by
\[
 L_X(w)=\sum_g\zc(X,\xi,g)\sum_{\ell\in\Lambda(Y,0)}
          \Psi_{X,g}(\ell)\,w(\ell).
\]
As in Lemma~\ref{hp:lem:positive}, for $h\in\{0,f_U\}$,
\[
 \sum_\ell\Psi_{X,g}(\ell)\Psi_{U,h}(\ell)=\Zb(M_U,A,g\cup h),
 \qquad
 \sum_\ell\Psi_{X,g}(\ell)\Psi_{V,0}(\ell)=\Zb(M_V,A,g\cup0).
\]
By Lemmas~\ref{hp:lem:kernel} and~\ref{hp:lem:phase},
\[
 \zc(M_U,\xi,g\cup h)
 =\zc(X,\xi,g)\zc(U,\xi_b,h),\qquad
 \zc(M_V,\xi,g\cup0)=\zc(X,\xi,g),
\]
where $\zc(U,\xi_b,0)=1$ and $\zc(U,\xi_b,f_U)=s$.
For $T=U,V$, the restriction $H^3(M_T)\to H^3(Y)$ factors
through $H^3(T)=0$. The pair sequence and excision therefore give
a surjection
\[
 R_T:=H^3(X,Y)\oplus H^3(T,Y)\longrightarrow H^3(M_T).
\]
Its fibres have equal cardinality. Since the complete summand in
\eqref{ss:Zf} is gauge invariant, its average over $R_T$ is the
same as its average over $H^3(M_T)$. Mod-two Poincar\'e duality on
a closed connected four-manifold gives
\[
 \frac{|H^3(M)|}{\sqrt{|H^2(M)|}}=2^{1-\chi(M)/2}.
\]
Consequently the coefficient of the sum over $R_T$ is
\[
 \frac{2^{1-\chi(M_T)/2}}{|R_T|}
 =\frac{2^{-\chi(X)/2}}{|H^3(X,Y)|}=:c_X
\]
for both fillings: $\chi(Y)=0$, while
$(\chi(U),|H^3(U,Y)|)=(0,2)$ and
$(\chi(V),|H^3(V,Y)|)=(2,1)$. Hence
\[
 \Zf(M_U,\xi)=c_XL_X(u_0+s\,u_1),\qquad
 \Zf(M_V,\xi)=c_XL_X(v).
\]
The two-handle invariance follows from
Proposition~\ref{hp:prop:gram}.

\subsection{The other handles}
\label{ss:other-handles}

A one-handle replaces $D^4\sqcup D^4$ by $C=S^3\times[0,1]$.
Let $X$ be the complement of the two balls, with boundary
$Y_0=S^3\sqcup S^3$; it may be disconnected. Choose the frames at
the eight vertices of the cylinder from its orientation and extend
them to $X$ \cite[Lemma~5.3]{Project}. Thus $A=0$ on $C$ for
either way of attaching the handle.

For both fillings $T$, we have $H^2(T)=0$; together with
$H^1(Y_0)=H^2(Y_0)=0$, Mayer--Vietoris identifies $H^2(X\cup T)$
with $H^2(X)$. The pair sequence for $(X\cup T,T)$ and excision
identify $H^3(X,Y_0)$ with the kernel of
$H^3(X\cup T)\to H^3(T)$. For the two balls this is all of
$H^3(X\cup T)$. For the cylinder, any class with nonzero restriction
has zero tensor by Lemma~\ref{hp:lem:charged}; a class in the kernel
has a representative vanishing on $C$.

For the remaining classes, Lemma~\ref{hp:lem:neutral} gives $P_0=cc^\dagger$, replacing the cylinder by
its two cone caps, using the same boundary identifications and
frames. A PL homeomorphism of a sphere extends over its cone, so the
capped manifold is the one before the handle; its $\Pin^+$ structure
is the one determined by the restriction to $X$, since that
structure extends uniquely across each ball. Lemma~\ref{hp:lem:kernel}
identifies the kernel factors, and hence $\Zf$ is unchanged. This comparison uses equality of
$H^2$ and the relative $H^3$ classes, not a formula assuming that
the closed level is connected. It therefore applies both when the
one-handle joins different components and when it joins two balls
in the same component.

A zero-handle adds a component $S^4$, and $\Zf(S^4)=B(S^4)=1$.
Handles of index three, four and five reverse the replacements for
index two, one and zero. Multiplicativity under disjoint union
follows from the definition \eqref{ss:Zf}.

\begin{proposition}\label{prop:bordism}
Let $W$ be a compact five-dimensional PL manifold with a $\Pin^+$
structure and boundary $M_0\sqcup M_1$, and let $\xi_0$, $\xi_1$ be
the structures induced using the inward normal on $M_0$ and the
outward normal on $M_1$. Then
$\Zf(M_0,\xi_0)=\Zf(M_1,\xi_1)$.
\end{proposition}
\begin{proof}
The bordism has a handle decomposition on
$M_0\times[0,1]$~\cite[Chapter~6]{RS}. Each handle changes the
boundary by one of the replacements considered above, in a region on
which the orientation background is trivial and on which the $\Pin^+$
structure is the one that extends over the handle. The identities of
Section~\ref{sec:local-handles} hold for all labellings of the
boundary of the piece that is replaced, hence for every exterior $X$.
\end{proof}

\section{The bordism character and the analytic comparison}
\label{sec:eta}

\subsection{The intrinsic bordism coordinate}
\label{ss:pin-bordism}

The standard calculation of smooth $\Pin^+$ bordism
\cite{ABP,Giambalvo}, \cite[Theorem~5.2]{KT} gives
\begin{equation}\label{eq:pin-bordism-coordinate}
 \Omega_4^{\Pin^+}\cong\Z/16,\qquad
 [M,\xi]=\kappa(M,\xi)[\RP^4,\xi_+],\qquad
 \kappa(\RP^4,\xi_+)=1.
\end{equation}
This defines $\kappa$; the tangential-to-normal convention is in Section~\ref{ss:pin}.

The inverse of $[M,\xi]$ in $\Pin^+$ bordism is represented by
$[M,\xi+w_1(M)]$ \cite[p.~190]{KT}; this is the change induced
by reversing the normal direction, as in
\cite[Lemma~1.10]{KT}. Consequently,
\begin{equation}\label{eq:pin-inverse}
 [M,\xi+w_1(M)]=-[M,\xi],\qquad
 \kappa(M,\xi+w_1(M))=-\kappa(M,\xi).
\end{equation}
There is also a bordism-parity relation
\begin{equation}\label{eq:bordism-parity}
 \kappa(M,\xi)\equiv\chi(M)
 \equiv\langle w_1(M)^4,[M]_2\rangle\pmod2.
\end{equation}
Indeed, all three quantities define $\Z/2$-valued bordism
characters; for the middle one use
$\chi(M)\equiv\langle w_4(TM),[M]_2\rangle$.
They agree on $\RP^4$, where their value is $1$.
Thus the parity statement used in Appendix~\ref{sec:census-application}
is a consequence of characteristic numbers and the bordism
generator, independently of the analytic comparison.

\paragraph{Spin manifolds.}
A spin four-manifold is a $\Pin^+$ boundary exactly when its signature
is divisible by $32$ \cite[Theorem~5.2 and Lemma~5.3]{KT}. Thus the
forgetful homomorphism $\Omega_4^{\Spin}\to\Omega_4^{\Pin^+}$ sends the
K3 generator to $8\in\Z/16$, and
\begin{equation}\label{eq:spin-kappa}
 \kappa(M,\xi)=8\,\frac{\sigma(M)}{16}\pmod{16}
\end{equation}
for every oriented spin four-manifold and every spin structure. Here
$\sigma(M)\in16\Z$ by Rokhlin's theorem \cite{Rokhlin}. In particular
$\kappa(\mathrm{K3})=8$ and $\kappa(S^2\times S^2)=0$.

\begin{remark}\label{rem:eta-topology}
Modulo $8$ the coordinate has a geometric description. Let $F$ be the
transverse self-intersection of a hypersurface dual to $w_1(M)$, with
the tangential $\Pin^-$ structure induced by $\xi$ and Brown invariant
$\beta(F)\in\Z/8$ \cite{Brown}. Then
\begin{equation}\label{eq:brown-kappa}
 \kappa(M,\xi)\equiv\pm\beta(F)\pmod8,
\end{equation}
with one convention-dependent sign \cite[p.~217]{KT}. This homomorphism
factors through topological $\Pin^+$ bordism \cite[Theorem~9.2]{KT};
the full coordinate modulo $16$ does not. For nonorientable
$C_2$ manifolds, the unordered reduction modulo $8$ gives the
Brown--Arf datum in the homotopy classification
\cite[Section~2 and Corollary~1]{HKT}.
\end{remark}

\subsection{The value on projective space}

\begin{proposition}\label{cal:rp4}
\[
 B(\mathbb{RP}^4)=\frac{2}{D}
 =\sqrt{\frac{2-\sqrt2}{2}}.
\]
\end{proposition}
\begin{proof}
Let $X_R$ be the four-pentachoron triangulation with isomorphism
signature and $f$-vector
\[
 \texttt{eLMQcbcddcddaaaa8a8a8a8a8a},\qquad (3,8,12,10,4).
\]
It is PL homeomorphic to $\RP^4$:
the quotient of the boundary of the five-dimensional cross-polytope
by the antipodal map reduces to $X_R$ by two edge collapses
\cite[Proposition~10.1]{Project}. It is also the example
\texttt{Example4.rp4()} of Regina~\cite{Regina} and the cellulation
(J3) of~\cite{TKBB}.

For a branching and compatible orientation background $A$, the
raw sum in \eqref{ss:Zb} at $f=0$ is
\begin{equation}\label{cal:rp4-raw}
 \sum_{a,b}\frac{\prod_t d_{a_t}}{\prod_\tau d_{b_\tau}}
       \prod_\sigma Z_{A,\sigma}^{\epsilon_\sigma}
 =139264+335872u^2=2(4+4u^2)^5=2D^{10}.
\end{equation}
The contraction in $\Q(u,i)$ gives the same sum for two branchings
of $X_R$ \cite{ExactSupplement}. Since
$2(f_0-f_1)-\chi=2(3-8)-1=-11$, this gives
$B(\RP^4)=D^{-11}(2D^{10})=2/D$.
The second expression follows from $D^2=4(2+\sqrt2)$.
\end{proof}

This agrees with the graphical evaluation
\cite[Eq.~(126) and Appendix~J.3]{TKBB},
\[
 B(\RP^4)=D^{-1}\sum_{a:T(a)=a}d_a\theta_a\eta_a(T,T).
\]
The two terms, for $a=0$ and $a=\psi$, are both $1$.

\subsection{Determination of the character}

\begin{proof}[Proof of Theorems~\ref{thm:B-bordism} and~\ref{thm:bordism}]
By Section~\ref{sec:bordism}, $\Zf$ is a multiplicative
function on $\Omega_4^{\Pin^+}$ with $\Zf(\varnothing)=1$.
The inverse relation \eqref{eq:pin-inverse} gives
\[
 \Zf(M,\xi)\Zf(M,\xi+w_1(M))=1.
\]
Thus it is nonzero on every bordism class and defines a
character with values in $\C^\times$. Since the group is
finite, these values are roots of unity.
Let $z=\Zf(\RP^4,\xi_+)$; the other structure represents
the inverse generator. Equation~\eqref{ss:Fourier} and
Proposition~\ref{cal:rp4} imply
\[
 z+z^{-1}=\sqrt2\,B(\RP^4)=\sqrt{2-\sqrt2}.
\]
The two solutions are $z=e^{3\pi i/8}$ and
$z=e^{-3\pi i/8}$. Since the projective class generates
the bordism group, this proves
\eqref{eq:fermionic-character}, with one fixed sign.
Translation by $w_1(M)$ permutes the structures and
negates $\kappa$, so either sign gives the same sum.
Equation~\eqref{ss:Fourier} now proves
\eqref{eq:global-bordism}. If $w_2(TM)\ne0$,
Proposition~\ref{prop:ward} gives $B(M)=0$.
\end{proof}

The coefficient $3$ is a unit modulo $16$, so the character for
a fixed $\Pin^+$ structure detects its entire bordism class. The
scalar $B$ sums over all structures and can vanish by cancellation.

\subsection{Comparison with the analytic eta invariant}
\label{ss:eta}

For Stolz's self-adjoint twisted $\Pin^+$ Dirac operator
$\mathcal D_\xi$ \cite[Sections~3 and~4]{Stolz}, count eigenvalues
with their complex multiplicities and set
\[
 \eta(\mathcal D_\xi;s)=\sum_{\lambda\ne0}
       \operatorname{sign}(\lambda)|\lambda|^{-s},\qquad
 \eta_+(M,\xi)
 =\frac{\eta(\mathcal D_\xi;0)+\dim_\C\ker\mathcal D_\xi}{2}
 \pmod{2\Z}.
\]
The eta function is evaluated by meromorphic continuation, regular
at zero~\cite{APS,Gilkey}. Stolz's bordism argument, using the even
complex index supplied by quaternionic linearity, makes this reduced invariant metric independent
and $\Pin^+$ bordism invariant \cite[Proposition~4.3]{Stolz}.

For this comparison choose $\xi_+$ to be the projective
structure for which Stolz's calculation gives
$\eta_+(\RP^4,\xi_+)=1/8$ \cite[Corollary~5.4]{Stolz},
reversing the previously chosen generator if necessary.
The preceding formulas remain valid under that reversal,
with the global sign $\varepsilon$ changed accordingly.
The homomorphism to $\R/2\Z$ defined by $\eta_+$ and
the homomorphism $\kappa/8$ agree on that generator.
Therefore
\begin{equation}\label{eq:eta-comparison}
 \eta_+(M,\xi)=\frac{\kappa(M,\xi)}8\pmod{2\Z},
 \qquad 8\eta_+(M,\xi)=\kappa(M,\xi)\in\Z/16.
\end{equation}
This comparison also proves the stated quantisation
$\eta_+\in(\tfrac18\Z)/2\Z$.

\begin{proof}[Proof of Corollary~\ref{cor:analytic-eta}]
Substitute \eqref{eq:eta-comparison} in
\eqref{eq:fermionic-character} and
\eqref{eq:global-bordism}.
\end{proof}

For example, the spin restriction \eqref{eq:spin-kappa}
becomes
\begin{equation}\label{eq:spin-eta}
 \eta_+(M,\xi)=\frac{\sigma(M)}{16}\pmod{2\Z},
\end{equation}
in agreement with \cite[Corollary~5.2]{Stolz}.
This permits the use of published eta values for smooth reference manifolds.

\section{Consequences and examples}
\label{sec:consequences}

\subsection{The field of values}

\begin{corollary}\label{ss:value-field}
For every closed PL four-manifold $M$,
\[
 B(M)\in D^{\chi(M)}\mathbb Q(\sqrt2)
       \subset\mathbb F=\mathbb Q(D),\qquad
 D=2\sqrt{2+\sqrt2}.
\]
Moreover,
\[
 \mathbb Q\bigl(B(M):M\text{ a closed PL four-manifold}\bigr)
 =\mathbb F.
\]
The field $\mathbb F$ is the real subfield of the sixteenth
cyclotomic field; it is cyclic of degree four over $\mathbb Q$.
\end{corollary}
\begin{proof}
Let $M$ be connected. If $M$ has no
$\operatorname{Pin}^+$ structure, Proposition~\ref{ss:vanishing} gives
$B(M)=0$. Otherwise put $\omega=e^{\pi i/8}$. Since
$\kappa(M,\xi)\in\mathbb Z/16$, every summand of \eqref{eq:global-bordism}
lies in $\mathbb Q(\omega)$.
By \eqref{eq:pin-inverse},
\[
 \kappa(M,\xi+w_1(M))=-\kappa(M,\xi)\pmod{16}.
\]
This permutation of structures sends each summand to its complex
conjugate, so their sum belongs to
\[
 \mathbb Q(\omega)\cap\mathbb R
 =\mathbb Q(\omega+\omega^{-1})=\mathbb Q(D/2)=\mathbb F.
\]
The prefactor $2^{\chi(M)/2-1}$ lies in
$\mathbb Q(\sqrt2)\subset\mathbb F$. Thus $B(M)\in\mathbb F$, and
multiplicativity under disjoint union covers disconnected manifolds.
The sharper assertion follows from the state-sum normalisation.
Writing its raw sum as $R_K\in\mathbb E=\Q(u,i)$ gives
\[
 D^{-\chi(M)}B(M)
   =D^{2(N_0-N_1-\chi(M))}R_K\in\mathbb E.
\]
It also lies in $\mathbb F$, so it belongs to
$\mathbb E\cap\mathbb F=\Q(\sqrt2)$ by
Appendix~\ref{ss:galois}. Equivalently, the values lie in
$\Q(\sqrt2)$ for even $\chi$ and in $D\Q(\sqrt2)$ for odd $\chi$.
Finally $B(\mathbb{RP}^4)=2/D$
generates $\mathbb Q(D)$. The degree and the Galois group are
computed in Appendix~\ref{ss:galois}.
\end{proof}

\subsection{Connected sums}

\begin{corollary}\label{thm:product}
For all closed connected PL four-manifolds $M$ and $N$, orientable or
not,
\[
 B(M\#N)=B(M)B(N).
\]
\end{corollary}
\begin{proof}
If $w_2(TM)\ne0$ or $w_2(TN)\ne0$, then $w_2(T(M\#N))\ne0$ and both
sides vanish by Proposition~\ref{prop:ward}. Otherwise restriction to
the two punctured summands identifies $\Pin^+(M\#N)$ with
$\Pin^+(M)\times\Pin^+(N)$. A one-handle gives a $\Pin^+$ bordism from
the disjoint union to the connected sum, so
$\kappa(M\#N,\xi\#\xi')=\kappa(M,\xi)+\kappa(N,\xi')$, and
$\chi(M\#N)=\chi(M)+\chi(N)-2$. Hence the sum in
\eqref{eq:global-bordism} for $M\#N$ is the product of the sums for $M$
and $N$, and
$2^{\chi(M\#N)/2-1}=2^{\chi(M)/2-1}\,2^{\chi(N)/2-1}$.
\end{proof}

The formula also follows directly from Lemma~\ref{hp:lem:neutral}, as in
\cite[Proposition~8.2]{Project}: if $x$ and $y$ are the boundary vectors
of the complements of a ball in $M$ and in $N$, then $B(M)=xc$,
$B(N)=c^\dagger y$ and $B(M\#N)=xP_0y$. Compare
\cite[Appendix~H, Eq.~(H1)]{TKBB}.

\subsection{The cosine formula and classification}
\label{sec:exact}

For a closed nonorientable four-manifold $M$ with $\pi_1(M)=C_2$
and $w_2(TM)=0$, the two $\Pin^+$ structures have opposite
bordism coordinates. Write
$\overline\kappa(M)\in(\Z/16)/\{\pm1\}$ for the resulting
unmarked coordinate. The bordism form of the stable
classification \cite[Theorem~B and Section~8]{Stolz},
based on Kreck's modified surgery \cite{Kreck99}, gives
\begin{equation}\label{eq:stolz}
 M\sim_{\mathrm{stDiff}}N
 \quad\Longleftrightarrow\quad
 \overline\kappa(M)=\overline\kappa(N).
\end{equation}
Here stabilisation allows different numbers of $H$ summands.
Equality of the coordinates implies equality of Euler
characteristics modulo two by \eqref{eq:bordism-parity};
balancing them reduces this statement to the
fixed-Euler-characteristic formulation. The comparison
\eqref{eq:eta-comparison} recovers Stolz's formulation
using opposite eta residues.

For any closed connected PL four-manifold put
\begin{equation}\label{eq:Bhat}
 \widehat B(M)=2^{-\chi(M)/2}B(M)
 =\frac12\sum_{\xi\in\Pin^+(M)}
       e^{3\pi i\kappa(M,\xi)/8}.
\end{equation}
Connected sum with $H$ increases $\chi$ by $2$ and
multiplies $B$ by $2$, so this normalisation is unchanged
by stabilisation.

\begin{corollary}\label{cor:c2-cosine}
For every closed connected nonorientable PL four-manifold with
$\pi_1(M)=C_2$ and $w_2(M)=0$,
\begin{equation}\label{eq:cosine}
 \widehat B(M)=\cos\!\left(\frac{3\pi}{8}\kappa(M,\xi)\right)
 =\cos\!\bigl(3\pi\eta_+(M,\xi)\bigr).
\end{equation}
The normalised invariant $\widehat B$ is a complete invariant of
stable diffeomorphism within this class. At fixed Euler
characteristic, $B$ is therefore complete.
\end{corollary}
\begin{proof}
The first equality is \eqref{eq:global-bordism} for the two
opposite bordism coordinates; the second is
\eqref{eq:eta-comparison}. The nine numbers
$\cos(3\pi k/8)$ for $k\in(\Z/16)/\{\pm1\}$ are distinct:
multiplication by $3$ is invertible modulo $16$, and cosine
identifies exactly opposite residues. Apply \eqref{eq:stolz}.
\end{proof}

\paragraph{Finite groups of order twice an odd integer.}
Corollary~\ref{cor:c2-cosine} extends as follows. Fix a finite group $G$ of
order $2\bmod4$, let $K$ be the kernel of its orientation character, and
suppose the quotient $C_2$ acts trivially on $H^*(BK;\Z)$.
Debray's classification~\cite[Theorem~4.1]{DebrayStable} identifies the
stable classes of tangential $\Pin^+$ four-manifolds with fundamental
group $G$ with $(\Z/16)/\{\pm1\}$.
There are two $\Pin^+$ structures, since $H^1(G;\F_2)=\F_2$.
Consequently $\widehat B=\cos(3\pi\kappa/8)$ is a complete invariant of
stable diffeomorphism; at fixed Euler characteristic, $B$ is complete. The hypothesis holds for every cyclic group
$C_{2m}$ with $m$ odd, in particular for the $C_6$ case below.
This statement concerns stable diffeomorphism; the unstabilized TOP
classification of Corollary~\ref{cor:all-c2-square} remains a $C_2$ result.

If $\overline\kappa(M)=\{\pm4\}$, the corollary gives $B(M)=0$ for a
manifold which admits a $\Pin^+$ structure. The manifolds with
$w_2\ne0$, on which $B$ vanishes as well, are not covered by it.

\begin{corollary}\label{cor:all-c2-square}\label{cor:c2-topological}
The function $B^2$ is a homotopy invariant on closed connected
nonorientable PL four-manifolds with fundamental group $C_2$.
For two such manifolds with $w_2(M)=w_2(N)=0$,
\[
 M\cong_{\mathrm{TOP}}N
 \quad\Longleftrightarrow\quad
 \chi(M)=\chi(N),\qquad B(M)^2=B(N)^2.
\]
The same pair $(\chi,B^2)$ classifies homotopy types within this
subclass.
\end{corollary}
\begin{proof}
The Wu classes determine $w_2$, so the condition $w_2=0$ is
invariant under homotopy equivalence. When $w_2\ne0$,
Proposition~\ref{prop:ward} applies.

When $w_2(TM)=0$, these manifolds have $w_2$-type III in
the normal-bundle convention of Hambleton, Kreck and Teichner.
Their normal $\Pin^-$ structure determines a topological
Brown--Arf invariant in $\Z/8$, defined geometrically in
\cite[Section~2]{HKT}; its unmarked value is taken up to sign.
The composite from tangential $\Pin^+$ bordism to this invariant
is a homomorphism $\Z/16\to\Z/8$ taking the class of $\RP^4$
to $\pm1$. Consequently it is $\pm\kappa$ modulo $8$, with
one fixed convention-dependent sign. Equivalently, use
the characteristic-surface description
\eqref{eq:brown-kappa}. By \cite[Corollary~1]{HKT},
homotopy equivalent type-III manifolds therefore satisfy
\[
 \kappa(N,\xi_N)=\pm\kappa(M,\xi_M)+8\epsilon\pmod{16},
 \qquad \epsilon\in\{0,1\},
\]
for suitable structures. Their Euler characteristics agree,
so \eqref{eq:cosine} gives $B(N)=\pm B(M)$.
The analytic $\Pin^c$ comparison in \cite[Theorem~4]{HKT}
is another description of this geometric invariant and
is not needed for this argument.

For the converse, \cite[Theorem~2]{HKT} classifies these
homeomorphism types by $\chi$, the number $\langle w_1^4,[M]_2\rangle$,
the residue of $\kappa$ in $(\Z/8)/\{\pm1\}$, and the
Kirby--Siebenmann invariant. The last invariant is zero for PL
manifolds, and \eqref{eq:bordism-parity} determines the characteristic
number from $\chi$. We have
\[
 \bigl(\cos^2(3\pi k/8)\bigr)_{k=0}^{4}
 =\left(1,\frac{2-\sqrt2}{4},\frac12,
          \frac{2+\sqrt2}{4},0\right).
\]
These five entries are distinct, so $2^{-\chi}B^2$ recovers the
required residue.
This proves the homeomorphism assertion. The homotopy classification
\cite[Corollary~1]{HKT} uses the same type-III invariants with the
Kirby--Siebenmann invariant omitted, proving the final assertion.
\end{proof}

The zero value causes no exception in this classification:
$B=0$ corresponds to $\kappa(M,\xi)=\pm4\pmod{16}$, a single stable
diffeomorphism class.

\subsection{Reference models}
\label{ss:models}

The reference-model values in this subsection are taken from the
cited geometric and analytic computations. The comparison
\eqref{eq:eta-comparison} converts their reduced eta residues to
bordism coordinates. This use of named smooth models is distinct
from Appendix~\ref{sec:census-application}, whose intrinsic
conclusions use only the specified report about actual
triangulations.

Put $r=2/D=\rstd$ and consider
\[
 E=S(2\gamma\oplus\R)\longrightarrow\RP^2,\qquad
 P_j=\mathop{\#}_{S^1}^{j}\RP^4\quad(j=2,3,4),
\]
where $\gamma$ is the tautological line bundle. Here $P_j$ is the
iterated circle sum with the generator structures chosen alike,
using \cite[Definition~2]{Torres}; its eta pair is $\{\pm j/8\}$
by \cite[Proposition~4, equation~(10)]{Torres}. The values of $B$ follow from
\eqref{eq:cosine}.

Let $Q$ be the fake projective space of Cappell and Shaneson
\cite{CS}. Its eta pair is
$\{1\pm1/8\}=\{\pm7/8\}$ modulo $2\Z$
\cite[Proposition~7.3 and Corollary~7.5]{Stolz}.
The manifold $Y$ of \cite[Proposition~15]{BaisTorres} is
homeomorphic to $E$ and has eta pair $\{1,1\}$.
The manifold $Z$ of \cite[Theorem~C and equation~(2.39)]{BaisTorres}
is homeomorphic to $P_2$. Equations~(2.27) and~(2.39)
there give its eta pair
$\{1\pm1/4\}=\{\pm3/4\}$ modulo $2\Z$.
Each of these models has exactly two $\Pin^+$ structures.

For compact tabulation put
$\zeta=e^{2\pi i/8}$ and $\omega=e^{\pi i/8}$, and use the
\emph{bordism phase multiset}
\[
 \mathcal E_+(M)
 =\{\omega^{\kappa(M,\xi)}:\xi\in\Pin^+(M)\}
 =\{e^{\pi i\eta_+(M,\xi)}:\xi\in\Pin^+(M)\}.
\]
The last equality explains the name \emph{eta phase multiset}.
Since the exponential is injective
on $\R/2\Z$, these phases retain all reduced eta residues
and their multiplicities. We have
$\zeta^8=1$, $\zeta^2=i$ and $\omega^2=\zeta$. By \eqref{eq:bordism-parity},
for even $\chi$ each phase is $\zeta^k$, $0\le k\le7$;
for odd $\chi$ it is $\omega\zeta^k$. A common factor written
outside a multiset multiplies every entry. In this notation,
Theorem~\ref{thm:eta} reads
\[
 B(M)=2^{\chi(M)/2-1}\sum_{q\in\mathcal E_+(M)}q^3.
\]

\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Manifold & $\chi$ & Eta phases $\mathcal E_+(M)$ & $B$ & $\widehat B$\\
\midrule
$\RP^4$ & $1$ & $\omega\{1,\zeta^7\}$ & $r$ & $r/\sqrt2$\\
$Q$ & $1$ & $\omega\{\zeta^3,\zeta^4\}$ & $-r$ & $-r/\sqrt2$\\
$E$ & $2$ & $\{1,1\}$ & $2$ & $1$\\
$Y$ & $2$ & $\{-1,-1\}$ & $-2$ & $-1$\\
$P_2$ & $2$ & $\{\zeta,\zeta^7\}$ & $-\sqrt2$ & $-1/\sqrt2$\\
$Z$ & $2$ & $\{\zeta^3,\zeta^5\}$ & $\sqrt2$ & $1/\sqrt2$\\
$P_3$ & $3$ & $\omega\{\zeta,\zeta^6\}$ & $-\sqrt{4+2\sqrt2}$ & $-D/4$\\
$P_4$ & $4$ & $\{\zeta^2,\zeta^6\}$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

The pairs $(\RP^4,Q)$, $(E,Y)$ and $(P_2,Z)$ are homeomorphic
but not stably diffeomorphic. In particular, every PL manifold
homeomorphic to $\RP^4$ has $B=r$ or $B=-r$, and $B=r$ selects
the standard stable class by
Corollaries~\ref{cor:c2-cosine} and~\ref{cor:all-c2-square}.

\subsection{Oriented spin manifolds}

\begin{corollary}\label{cor:spin-state}
For a closed connected oriented spin PL four-manifold,
\begin{equation}\label{eq:spin-state}
 B(M)=2^{\chi(M)/2-1+b_1(M)}
              (-1)^{\sigma(M)/16}
      =2^{b_2(M)/2}(-1)^{\sigma(M)/16}.
\end{equation}
The normalised value records the signature modulo $32$:
\[
 \frac{B(M)}{\sqrt{|H^2(M;\F_2)|}}
 =\begin{cases}
  +1,&\sigma(M)\equiv0\pmod{32},\\
  -1,&\sigma(M)\equiv16\pmod{32}.
 \end{cases}
\]
Thus two such manifolds have equal $B$ if and only if their
mod-two second Betti numbers agree and their signatures are congruent
modulo $32$. In particular, $B(S^4)=1$, $B(S^2\times S^2)=2$, and
$B(\mathrm{K3})=-2^{11}$.
\end{corollary}
\begin{proof}
Rokhlin's theorem gives $\sigma(M)\in16\Z$ \cite{Rokhlin}.
The spin-to-pin bordism map \eqref{eq:spin-kappa} applies
to every spin structure, and there are $2^{b_1(M)}$ such
structures. Substituting into \eqref{eq:global-bordism} gives
$e^{3\pi i\kappa/8}=(-1)^{\sigma(M)/16}$.
Now use $\chi=2-2b_1+b_2$.
The remaining assertions follow; the K3 surface has $\chi=24$ and
$\sigma=-16$.
\end{proof}

\begin{corollary}[The oriented shadow]\label{cor:oriented-background}
For a closed connected oriented PL four-manifold $M$ and every
$f\in Z^3(K;\F_2)$,
\[
 |Z_{\mathrm b}(K,0,f)|
 =2^{b_2(M)/2}\,\delta_{[f],0}\,\delta_{w_2(TM),0}.
\]
If $M$ is spin, then for every spin structure $\xi$,
\begin{equation}\label{eq:spin-background}
 Z_{\mathrm b}(K,0,f)\,z_{\mathrm c}(K,\xi,f)
 =2^{b_2(M)/2}(-1)^{\sigma(M)/16}\,\delta_{[f],0}.
\end{equation}
\end{corollary}
\begin{proof}
For spin $M$, the function $\xi\mapsto Z_{\mathrm f}(M,\xi)$ is the constant
$(-1)^{\sigma(M)/16}$, so Fourier inversion on the torsor of spin
structures gives \eqref{eq:spin-background}. Taking absolute values
and applying Proposition~\ref{prop:ward} in the nonspin case gives the
first assertion.
\end{proof}

This is \cite[Eq.~(101)]{TKBB} for the category $\mathrm{SO}(3)_3$.
For a nonzero exact representative $f$, the factor $z_{\mathrm c}$ in
\eqref{eq:spin-background} records the gauge-dependent sign.

\subsection{The manifolds of \texorpdfstring{\cite{Project}}{[H]}}
\label{ss:pair}

Let $X_R$, $X_H$ and $X_K$ be the triangulations of $\RP^4$,
$S^2\times S^2$ and the K3 surface used in~\cite{Project}, and
\[
 M_0=X_R\#11X_H,\qquad M_1=X_R\#X_K.
\]
The triangulation $X_K$ is a closed simply connected PL manifold
with $\chi=24$, whose intersection form is even of signature $-16$
\cite[Section~10]{Project}. It is therefore spin, and
Corollary~\ref{cor:spin-state} gives $B(X_K)=-2^{11}$; this does not
use an identification of $X_K$ with the K3 surface. By
Corollary~\ref{thm:product} and
Propositions~\ref{cal:product} and~\ref{cal:rp4},
\[
 B(M_0)=\frac{2^{12}}{D},\qquad B(M_1)=-\frac{2^{12}}{D}.
\]
In terms of \eqref{eq:cosine}, both manifolds have $\chi=23$, and
their eta pairs are $\{\pm1/8\}$ and $\{\pm7/8\}$.

These values agree with the contractions of~\cite{Project}. Under the
specialisation $(u,i,D)\mapsto(17,15,16)$ to $\F_{113}$ the numbers
$2/D$, $-2^{11}$, $2^{12}/D$ and $-2^{12}/D$ have the residues $99$,
$99$, $30$ and $83$, which are the values $B_{113}(X_R)$,
$B_{113}(X_K)$, $B_{113}(M_0)$ and $B_{113}(M_1)$ of
\cite[Theorem~1.1]{Project}. Moreover $-2^{11}\equiv8\pmod{257}$ is
the value of $B_{257}(X_K)$ found there. The equality
$B(X_K)=-2^{11}$ was asked for in \cite[Remark~9.1 and
Section~11]{Project}.

\section{The stable \texorpdfstring{$B$}{B}-invariant and stable diffeomorphism classes}
\label{sec:stable-B}

The object studied in this section is the set of stable smooth classes
over a fixed stable topological type. We allow the underlying
topological manifold to be stabilised before choosing a smoothing.
The normalised invariant $\widehat B$ distinguishes the two stable
smooth classes whenever the manifold is nonorientable and
$\widehat B\ne0$. At zero, either one or two classes can occur, even
among manifolds admitting a tangential $\Pin^+$ structure.

\subsection{Stable classes over a fixed stable topological type}
\label{ss:stable-fibre-definition}

Put $H=S^2\times S^2$. Recall our convention
\begin{equation}\label{eq:stable-CAT}
 M\sim_{\mathrm{stCAT}}N
 \quad\Longleftrightarrow\quad
 M\#rH\cong_{\mathrm{CAT}}N\#sH
 \quad\text{for some }r,s\ge0,
 \qquad \mathrm{CAT}\in\{\mathrm{Diff},\mathrm{TOP}\}.
\end{equation}
The numbers $r$ and $s$ may differ. If $\chi(M)=\chi(N)$, equality
of the Euler characteristics of the stabilised manifolds forces
$r=s$. Thus the fixed-Euler-characteristic version of modified
surgery and the convention \eqref{eq:stable-CAT} give the same
equivalence relation on manifolds with a prescribed Euler
characteristic; compare \cite[Theorem~C]{Kreck99} and
\cite[Theorem~2.5]{DebrayStable}.

\begin{definition}\label{def:stable-smooth-fibre}
Let $X$ be a closed connected topological four-manifold whose stable
homeomorphism class contains a smooth representative. Define
\[
 \begin{gathered}
 \mathcal S_{\mathrm{st}}(X)
 =
 \bigl\{[M]_{\mathrm{stDiff}}:
 M\text{ is closed, connected and smooth, and }
 M\sim_{\mathrm{stTOP}}X\bigr\},\\
 s_{\mathrm{st}}(X)=|\mathcal S_{\mathrm{st}}(X)|.
 \end{gathered}
\]
The classes are unmarked: no homeomorphism to a reference manifold,
normal smoothing, or $\Pin^+$ structure is retained.
\end{definition}

Equivalently, take smooth structures on all the topological
manifolds $X\#kH$, $k\ge0$, and identify two when their smooth
stabilisations are diffeomorphic at a common later level. If
$M_i$ is homeomorphic to $X\#k_iH$, this means
\[
 M_1\#(L-k_1)H\cong_{\mathrm{Diff}}
 M_2\#(L-k_2)H
 \quad\text{for some }L\ge k_1,k_2.
\]
Every class in Definition~\ref{def:stable-smooth-fibre} has such a
representative. This definition neither fixes the Euler
characteristic nor counts ordinary diffeomorphism types at one
finite stabilisation. In particular, both stable smooth classes
may occur after stabilisation even if only one is represented on
the original topological manifold. The set
$\mathcal S_{\mathrm{st}}(X)$ depends only on $[X]_{\mathrm{stTOP}}$.

By \eqref{eq:Bhat} and Corollary~\ref{thm:product},
\begin{align}
 \widehat B(M)
 &=2^{-\chi(M)/2}B(M)
   =\frac12\sum_{\xi\in\Pin^+(M)}
                  e^{3\pi i\kappa(M,\xi)/8},\label{eq:stable-B}\\
 \widehat B(M\#H)&=\widehat B(M),\qquad
 \widehat B(M\#\mathrm{K3})=-\widehat B(M).
 \label{eq:stable-B-K3}
\end{align}
Indeed, $\chi(\mathrm{K3})=24$ and $B(\mathrm{K3})=-2^{11}$.
On a manifold admitting $\Pin^+$ structures, the sign change
also follows directly from the connected-sum bordism:
$\kappa(M\#\mathrm{K3},\xi\#\xi_{\mathrm{K3}})
=\kappa(M,\xi)+8$, and $e^{3\pi i\cdot8/8}=-1$.
If no such structure exists, both scalar values are zero.
More generally,
$\widehat B(M\#N)=2\widehat B(M)\widehat B(N)$.
Thus $\widehat B$ is an invariant of stable diffeomorphism.

\subsection{The smooth-to-topological fibre}
\label{ss:stable-comparison}

A \emph{normal $1$-type} is a factorisation of the stable
normal classifying map
\[
 M\xrightarrow{\ \widetilde\nu_M\ }B\xrightarrow{\ \nu\ }BO
\]
with $\widetilde\nu_M$ $2$-connected and $\nu$
$2$-coconnected. A choice of the lift $\widetilde\nu_M$
is a \emph{normal $1$-smoothing}. It retains the fundamental
group and the relevant stable-normal characteristic data.
For a nonorientable four-manifold with spin universal
cover, the normal type is specified by
$(\pi,w,v)$. For the classifying map $c:M\to B\pi$,
these classes satisfy
$c^*w=w_1(TM)$ and $c^*v=w_2(TM)+w_1(TM)^2$
\cite[Section~3]{KasprowskiPowell}.

The group $\Omega_4(\nu)$ remembers this lift during
bordism. Modified surgery relates its classes, modulo
changes of normal marking, to stable diffeomorphism.
There is a corresponding TOP normal type
$\nu^{\mathrm{TOP}}$ and a forgetful map between the
two bordism groups. This is the comparison used below.
Forgetting to ordinary $\Pin^+$ bordism, when the
tangential structure is available, discards fundamental-group
data and cannot by itself prove the general classification.
We also record the result over a fixed topological manifold,
since it applies directly to the census.

\begin{theorem}[The nonorientable stable smooth fibre]
\label{thm:stable-fibre}
\label{prop:stable-K3-alternative}
\label{thm:stable-exactly-two}
Let $X$ be a closed connected nonorientable smooth four-manifold.
Then
\begin{equation}\label{eq:top-K3-replacement}
 X\#\mathrm{K3}\cong_{\mathrm{TOP}}X\#11H
\end{equation}
and
\[
 \mathcal S_{\mathrm{st}}(X)
 =\bigl\{[X]_{\mathrm{stDiff}},
         [X\#\mathrm{K3}]_{\mathrm{stDiff}}\bigr\}.
\]
The two displayed classes may coincide; thus $s_{\mathrm{st}}(X)=1$
if and only if $X\#\mathrm{K3}\sim_{\mathrm{stDiff}}X$.
If $\widehat B(X)\ne0$, they are distinct and
\[
 s_{\mathrm{st}}(X)=2,\qquad
 \widehat B:\mathcal S_{\mathrm{st}}(X)
 \xrightarrow{\;\cong\;}
 \{\widehat B(X),-\widehat B(X)\}.
\]
\end{theorem}
\begin{proof}
Let $X_{-E_8}$ be the simply connected topological four-manifold
with intersection form $-E_8$. The topological decomposition
$\mathrm{K3}\cong X_{-E_8}\#X_{-E_8}\#3H$, orientation reversal
of one summand through the nonorientable $X$, and
$X_{-E_8}\#(-X_{-E_8})\cong_{\mathrm{TOP}}8H$ give
\eqref{eq:top-K3-replacement}
\cite[proof of Proposition~4.1]{KasprowskiPowell}. Hence
$X\#\mathrm{K3}$ belongs to the fibre. If the universal cover
of $X$ is nonspin, Gompf's stabilisation theorem gives a single
stable smooth class, in the form recalled in
\cite[Remark~1.1]{KasprowskiPowell}; see also~\cite{Gompf}.

Otherwise let $M\sim_{\mathrm{stTOP}}X$ be smooth. After stabilising
$M$ and $X$, which preserves their stable classes and those of their
K3 sums, we may assume that they are homeomorphic. Choose compatible
normal $1$-smoothings, with common normal $1$-type $\nu$.
Their classes have the same image in topological normal bordism.
The kernel of
\begin{equation}\label{eq:normal-bordism-kernel}
 \Omega_4(\nu)\longrightarrow\Omega_4(\nu^{\mathrm{TOP}})
\end{equation}
is generated by $[\mathrm{K3}]$, of order at most two
\cite[proof of Proposition~4.1]{KasprowskiPowell}. If the normal
bordism classes agree, modified surgery gives
$M\sim_{\mathrm{stDiff}}X$. In the other case, adding $11H$ to $M$
balances the Euler characteristics of $M\#11H$ and $X\#\mathrm{K3}$;
the same theorem gives
\[
 M\#11H\#kH\cong_{\mathrm{Diff}}X\#\mathrm{K3}\#kH
 \quad\text{for some }k\ge0
\]
\cite[Theorem~3.2]{KasprowskiPowell}. With
\eqref{eq:stable-CAT}, these are exactly the two asserted
possibilities.

By \eqref{eq:stable-B-K3}, $\widehat B$ is constant on stable
diffeomorphism classes and changes sign under connected sum with
K3. When $\widehat B(X)\ne0$, the two candidates therefore have
distinct values, proving the bijection.
\end{proof}

\begin{corollary}[Stable homeomorphism and the scalar invariant]
\label{cor:topological-sign}\label{cor:stable-fibre}
For every $X$ as in Definition~\ref{def:stable-smooth-fibre},
$1\le s_{\mathrm{st}}(X)\le2$, with $s_{\mathrm{st}}(X)=1$ if
$X$ is orientable or its universal cover is nonspin.
For stably homeomorphic closed connected PL four-manifolds $M,N$,
\[
 \widehat B(N)=\pm\widehat B(M).
\]
Thus $\widehat B^2$ is an invariant of stable homeomorphism.
If $\widehat B(M)\ne0$, then
\[
 M\sim_{\mathrm{stDiff}}N
 \quad\Longleftrightarrow\quad
 \widehat B(M)=\widehat B(N).
\]
For homeomorphic $M,N$ we also have $B(N)=\pm B(M)$, so $B^2$
is an invariant of the underlying topological manifold; equality
of the two $B$-values is equivalent to equality of their
$\widehat B$-values.
\end{corollary}
\begin{proof}
Choose a smooth representative of each stable TOP type in
Definition~\ref{def:stable-smooth-fibre}; the fibre depends only on
that type. The bounds and the nonorientable assertions follow from
Theorem~\ref{thm:stable-fibre} and its proof. Gompf's theorem gives
the single-class assertion in the orientable case~\cite{Gompf}.
The PL statements follow through the smoothing comparison of
Section~\ref{ss:smoothing}. Stable diffeomorphism invariance of
$\widehat B$ and its sign change under K3 give the displayed
formula and the nonzero criterion. Homeomorphic manifolds have
equal Euler characteristic, giving the assertions about $B$.
\end{proof}

The completeness statement concerns a fixed stable TOP fibre.
For nonorientable manifolds with fundamental group $C_2$ and a
tangential $\Pin^+$ structure, Corollaries~\ref{cor:c2-cosine}
and~\ref{cor:all-c2-square} give the stronger classifications.

\begin{corollary}[A universal stabilised exotic pair]
\label{cor:universal-stabilized-pair}
If $X$ is a closed connected nonorientable smooth four-manifold
with $\widehat B(X)\ne0$, then $X\#\mathrm{K3}$ and $X\#11H$
are homeomorphic but not stably diffeomorphic. Thus both stable
smooth classes are represented by smoothings of the topological
manifold $X\#11H$.
\end{corollary}

This conclusion concerns stable classes. It does not count ordinary
diffeomorphism types or require both classes on the unstabilised $X$.

\subsection{Vanishing and examples with one or two classes}
\label{ss:stable-zero-cases}

There are two reasons for $\widehat B$ to vanish: the set of
$\Pin^+$ structures may be empty, or the phases in
\eqref{eq:stable-B} may cancel. These possibilities have different
geometric meanings, and neither forces uniqueness of the stable
smooth class.

\paragraph{Orientable manifolds.}
For orientable $X$, Corollary~\ref{cor:stable-fibre} always gives
$s_{\mathrm{st}}(X)=1$. If $X$ is spin, then
Corollary~\ref{cor:spin-state} gives
\[
 \widehat B(X)=2^{b_1(X)-1}(-1)^{\sigma(X)/16}\ne0.
\]
For example, $\widehat B(S^4)=1/2$ and
$\widehat B(\mathrm{K3})=-1/2$. If $X$ is nonspin, then
$\widehat B(X)=0$; $\CP^2$ is an example with nonspin universal
cover. There are also orientable nonspin examples with spin
universal cover. One is
\[
 J=S(3\gamma)
   \cong (S^2\times S^2)/((u,v)\sim(-u,-v)),
 \qquad p:J\longrightarrow\RP^2.
\]
Writing $a=w_1(\gamma)$, the stable tangent
identity $TJ\oplus\R^2\cong6p^*\gamma$ gives
$w_1(J)=0$ and $w_2(TJ)=p^*(a^2)\ne0$.
The pullback is injective because the sphere bundle has a
section. Its universal cover is $H$.
These examples explain the nonorientability hypothesis in
Theorem~\ref{thm:stable-exactly-two}.

\paragraph{Nonspin universal cover.}
A tangential $\Pin^+$ structure pulls back to a spin structure
on the universal cover. Thus, if the universal cover is nonspin,
$X$ is not $\Pin^+$ and $\widehat B(X)=0$.
Nevertheless $s_{\mathrm{st}}(X)=1$ by
Corollary~\ref{cor:stable-fibre}. For example,
$X=\RP^4\#\CP^2$ has universal cover
$\CP^2\#\overline{\CP}^{\,2}$, which is nonspin.

\paragraph{Spin universal cover without a tangential $\Pin^+$ structure.}
Here again $\widehat B=0$, but either value of $s_{\mathrm{st}}$
can occur. The product $F=\RP^2\times S^2$ has spin universal
cover and
$w_2(TF)=w_1(F)^2\ne0$. It is tangential $\Pin^-$, and the
$C_2$, $\Pin^-$ classification gives $s_{\mathrm{st}}(F)=1$
\cite[Theorem~4.1]{DebrayStable}.

For a two-class example, let $a,b$ be a basis of
$H^1(T^2;\F_2)$, and let $\lambda_c$ denote the real line
bundle with first Stiefel--Whitney class $c$. Put
\begin{equation}\label{eq:nonpin-sphere-bundle}
 X_T=S(\R\oplus\lambda_b\oplus\lambda_{a+b})
       \xrightarrow{\ p\ }T^2.
\end{equation}
The trivial summand gives a section, and the stable tangent
bundle formula for a sphere bundle gives
\[
 \pi_1(X_T)=\Z^2,\qquad
 w_1(X_T)=p^*a,\qquad
 w_2(TX_T)=p^*(ab)\ne0.
\]
Its universal cover is $S^2\times\R^2$, which is spin.
The associated disk bundle is a nullbordism over the normal
$1$-type $(\Z^2,a,ab)$, where the last entry is $w_2(\nu X_T)$;
here $a^2=0$. Since $a^3=a(ab)=0$ and $\Z^2$ has
cohomological dimension two, the K3 class is nonzero in this
normal bordism group
\cite[Theorem~A(iii) and proof of Proposition~4.1]{KasprowskiPowell}.
The classes of $X_T$ and $X_T\#\mathrm{K3}$ are respectively zero
and this nonzero class. Automorphisms of the normal $1$-type
fix zero, so modified surgery cannot identify them.
Consequently
\[
 \widehat B(X_T)=0,\qquad s_{\mathrm{st}}(X_T)=2.
\]
This sphere bundle realises the normal type in
\cite[Remark~1.3]{KasprowskiPowell}; it admits neither
tangential $\Pin^+$ nor $\Pin^-$ structures.

\paragraph{Tangential $\Pin^+$ and nonzero stable $B$.}
The universal cover is automatically spin, and
Theorem~\ref{thm:stable-exactly-two} applies. For example,
$\widehat B(\RP^4)=\cos(3\pi/8)\ne0$, and the two classes
are already represented on the unstabilised topological
$\RP^4$ by $\RP^4$ and the Cappell--Shaneson manifold $Q$.

\paragraph{Tangential $\Pin^+$ and zero stable $B$.}
In the $C_2$ case, \eqref{eq:cosine} gives
\[
 \widehat B(X)=0
 \quad\Longleftrightarrow\quad
 \kappa(X,\xi)=\pm4\pmod{16}.
\]
Adding K3 sends $4$ to $12=-4$, so it fixes this unmarked
stable class. Hence $s_{\mathrm{st}}(X)=1$.
An explicit example is the circle sum
\[
 P_4=\mathop{\#}_{S^1}^{4}\RP^4,
 \qquad
 \chi(P_4)=4,\qquad
 \{\eta_+(P_4,\xi):\xi\in\Pin^+(P_4)\}
 =\{\tfrac12,-\tfrac12\}.
\]
Here the generator structures are chosen alike, extending
the notation of Section~\ref{ss:models}. The circle-sum
construction and its bordism additivity, equivalently eta
additivity, are as in
\cite[Definition~2 and Propositions~1, 3 and~4]{Torres}.
For general fundamental groups the zero case need not have
one class. We next construct a $\Pin^+$ example with two.

\subsection{The bordism function on the Pin torsor at zero}
\label{ss:affine-eta-zero}

For a manifold $M$ admitting a $\Pin^+$ structure, the set
$\Pin^+(M)$ is a torsor for $H^1(M;\F_2)$. Its bordism function
\[
 \kappa_M:\Pin^+(M)\longrightarrow\Z/16,\qquad
 \kappa_M(\xi)=\kappa(M,\xi),
\]
records more information than the unordered multiset of its
values. The domain and its natural isomorphisms are affine;
the function itself need not be affine-linear.
A diffeomorphism preserves $\kappa_M$ and translation by
$w_1(M)$. Since $H$ has a unique spin structure and is
$\Pin^+$ nullbordant, the torsor with this function is
unchanged by $H$-stabilisation.
The analytic comparison identifies the function with
$8\eta_+$, but the argument below uses bordism alone.
For nonorientable $M$, \eqref{eq:pin-inverse} gives
\[
 \kappa_M(\xi+w_1(M))=-\kappa_M(\xi),
\]
so the unordered label $\{\pm\kappa_M\}$ is a function on
the affine quotient $\Pin^+(M)/\langle w_1(M)\rangle$.

\begin{lemma}[Vanishing and the unordered bordism multiset]
\label{lem:zero-bordism-multiset}
Let $M$ be a closed connected PL four-manifold admitting a
$\Pin^+$ structure, and let
\[
 m_k=\#\{\xi\in\Pin^+(M):\kappa(M,\xi)=k\},
 \qquad k\in\Z/16.
\]
Then
\[
 \widehat B(M)=0
 \quad\Longleftrightarrow\quad
 m_{k+8}=m_k\quad\text{for every }k\in\Z/16.
\]
Consequently, $M$ and $M\#\mathrm{K3}$ have the same complete
unordered multiset of $\Pin^+$ bordism coordinates if and only
if $\widehat B(M)=0$.
\end{lemma}
\begin{proof}
Put $\rho=e^{3\pi i/8}$, a primitive sixteenth root of unity.
Equation~\eqref{eq:stable-B} gives
\[
 2\widehat B(M)
 =\sum_{k=0}^{15}m_k\rho^k
 =\sum_{k=0}^{7}(m_k-m_{k+8})\rho^k.
\]
The minimal polynomial of $\rho$ over $\Q$ is
$\Phi_{16}(t)=t^8+1$, so $1,\rho,\ldots,\rho^7$ are
linearly independent over $\Q$. Hence the last sum vanishes
exactly when all eight differences vanish. Irreducibility of
$t^8+1$ also follows directly from Eisenstein's criterion at
$2$ after substituting $t+1$ for $t$.
Finally, connected sum with K3 identifies the two $\Pin^+$
torsors and adds $8$ to every bordism coordinate, by additivity of the bordism class and the spin-to-pin map of
Section~\ref{ss:pin-bordism}.
\end{proof}

In particular, when a nonorientable stable topological type
has two stable smooth classes, the complete unordered multiset
distinguishes them exactly when $\widehat B\ne0$:
Theorem~\ref{prop:stable-K3-alternative} represents the
two classes by $M$ and $M\#\mathrm{K3}$. At zero, their
unordered multisets agree, although the bordism functions on
their $\Pin^+$ torsors can still differ, as follows.

\begin{proposition}[Two stable classes with vanishing stable $B$]
\label{prop:pin-zero-two}
There is a closed connected nonorientable smooth four-manifold
$X_0$ such that
\[
 \pi_1(X_0)\cong(C_2)^5,\qquad w_2(TX_0)=0,\qquad
 \widehat B(X_0)=0,\qquad s_{\mathrm{st}}(X_0)=2.
\]
Moreover, $X_0$ and $X_0\#\mathrm{K3}$ have the same complete
unordered multiset of $\Pin^+$ bordism coordinates,
and hence the same reduced eta multiset.
\end{proposition}
\begin{proof}
Let $G=\F_2\oplus\F_2^4$, with orientation character
$w:G\to\F_2$ given by the first projection. Identify
$0,\ldots,15$ with their binary vectors in $\F_2^4$, and choose
\begin{equation}\label{eq:zero-pin-multiplicities}
 (n_v)_{v=0}^{15}
 =(3,2,1,0,\ 1,0,0,0,\ 1,-1,0,0,\ 0,0,-1,1).
\end{equation}
Since $\sum_v|n_v|=11$, form a connected sum $M_0$ of eleven
copies of $\RP^4$. For each $v$, take $|n_v|$ summands whose
fundamental-group generators map to $(1,v)\in G$, and choose
their $\Pin^+$ structures to have $\kappa$-value
$\operatorname{sign}(n_v)$. This defines a $\Pin^+$ structure
$\xi_0$ and a map $c_0:M_0\to BG$ with
$c_0^*w=w_1(M_0)$. The induced homomorphism on fundamental
groups is surjective, since the support contains
$v=0,1,2,4,8$.

Choose finitely many embedded circles normally generating
the kernel of $(c_0)_*$. They are orientation-preserving,
because their images in $G$ are trivial, and hence their
rank-three normal bundles are trivial. Perform surgery on
these circles, choosing in each case the framing for which
$\xi_0$ extends over the five-dimensional surgery trace.
The map to $BG$ also extends, since each attaching circle
maps trivially to $G$. The resulting closed connected smooth
manifold $X_0$ has a $\Pin^+$ structure $\xi$ and a map
$c:X_0\to BG$ inducing $\pi_1(X_0)\cong G$.
This is the usual normal-surgery realisation of a normal
bordism class; compare \cite[Section~3]{Kreck99}.

Every twist pulled back from $H^1(BG;\F_2)$ extends over
the same trace. Since $c^*$ is an isomorphism on $H^1$,
these twists give all thirty-two $\Pin^+$ structures on
$X_0$. Write a character of $G$ as
$(a,y)\in\F_2\oplus\F_2^4$. On a summand indexed by $v$,
twisting by this character changes its $\kappa$-value by the
sign $(-1)^{a+y\cdot v}$. Bordism invariance and additivity
therefore give
\begin{equation}\label{eq:zero-pin-eta-function}
 \kappa_{X_0}\bigl(\xi+c^*(a,y)\bigr)
   =(-1)^a f(y)\pmod{16},
 \qquad
 f(y)=\sum_{v=0}^{15}n_v(-1)^{y\cdot v}.
\end{equation}
The values of $f$ modulo $16$, in order $y=0,\ldots,15$, are
\begin{equation}\label{eq:zero-pin-eta-table}
 (7,3,5,5,\ 5,5,3,15,\ 7,3,5,13,\ 5,13,3,15).
\end{equation}

The quotient
$\Pin^+(X_0)/\langle w_1(X_0)\rangle$ is the affine space
$\F_2^4$ with coordinate $y$. For $j\in\{1,3,5,7\}$, let
$C_j$ be the set on which the unordered bordism label is
$\{\pm j\}$. Equation~\eqref{eq:zero-pin-eta-table} gives
\[
\begin{array}{c|l}
 j&C_j\\ \hline
 1&\{7,15\}\\
 3&\{1,6,9,11,13,14\}\\
 5&\{2,3,4,5,10,12\}\\
 7&\{0,8\}.
\end{array}
\]
Thus the multiplicity of each of $1,15,7,9$ among the
thirty-two bordism coordinates is $2$, and the multiplicity
of each of $3,13,5,11$ is $6$. These multiplicities are
unchanged by adding $8$. Lemma~\ref{lem:zero-bordism-multiset}
gives $\widehat B(X_0)=0$ and the asserted equality of the
unordered bordism-coordinate multisets. The reduced eta
multisets agree by \eqref{eq:eta-comparison}.

It remains to show that K3 addition is not absorbed by
stable diffeomorphism. Adding K3 adds $8$ to every
$\kappa$-value, so it interchanges the labels
$1\leftrightarrow7$ and $3\leftrightarrow5$.
A stable diffeomorphism preserves translation by $w_1$
and would therefore induce an affine bijection of the
quotient $\F_2^4$ making these interchanges.

All sums and differences in the following argument are
vector sums in $\F_2^4$, equivalently bitwise exclusive-or
in the displayed integer notation. A four-element subset
of $\F_2^4$ is an affine plane exactly when its elements
sum to zero, and affine bijections preserve such planes.
The set $C_5$ contains at least the two distinct planes
\[
 \{2,3,4,5\},\qquad \{2,4,10,12\}.
\]
In contrast, $C_3$ contains exactly one affine plane,
$P=\{1,6,9,14\}$. Indeed, a different plane meets $P$
in at most two points. Since $C_3\setminus P=\{11,13\}$,
such a plane contained in $C_3$ would have to be
$\{p,p',11,13\}$ with distinct $p,p'\in P$ and
$p+p'=11+13=6$. The nonzero differences between points
of $P$ are $7,8,15$, so this is impossible.
Consequently no affine bijection carries $C_3$ to $C_5$.
It follows that
$X_0\#\mathrm{K3}\not\sim_{\mathrm{stDiff}}X_0$.
Theorem~\ref{prop:stable-K3-alternative} now gives
$s_{\mathrm{st}}(X_0)=2$.
\end{proof}

The arithmetic table and the affine obstruction in this proof
give a finite certificate; no exhaustive search is a hypothesis.
Thus $s_{\mathrm{st}}=2$ need not imply $\widehat B\ne0$,
even for tangential $\Pin^+$ manifolds. The bordism function on the torsor can distinguish
the two stable smooth classes when both the scalar
$\widehat B$ and the unordered bordism-coordinate multiset agree.

\subsection{Summary of the possibilities}
\label{ss:stable-cases-summary}

Table~\ref{tab:stable-B-cases} lists the possible combinations.
The examples $J$, $X_T$, $P_4$ and $X_0$ are those of
Sections~\ref{ss:stable-zero-cases} and~\ref{ss:affine-eta-zero}.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.25}
\caption{Stable smooth classes over a fixed stable TOP type.
Nonzero $\widehat B$ values appear in brackets.}
\label{tab:stable-B-cases}
\begin{tabular}{@{}ccccccl@{}}
\toprule
Case & Orientable
 & \shortstack{$\Pin^+$ / $\Spin$\\$w_2(TX)=0$}
 & $\widetilde X$ Spin
 & $\widehat B$
 & $s_{\mathrm{st}}$
 & Example\\
\midrule
$1$ & \multirow[t]{3}{*}{Yes}
 & Yes & Yes & $\ne0$ & $1$ & $S^4\;[1/2]$\\
\cmidrule(l){3-7}
$2$ & & \multirow[t]{2}{*}{No}
 & Yes & $0$ & $1$ & $J=S(3\gamma)$\\
\cmidrule(l){4-7}
$3$ & & & No & $0$ & $1$ & $\CP^2$\\
\midrule
$4$ & \multirow[t]{6}{*}{No}
 & \multirow[t]{3}{*}{Yes}
 & \multirow[t]{3}{*}{Yes}
 & $\ne0$ & $2$ & $\RP^4\;[\cos(3\pi/8)]$\\
\cmidrule(l){5-7}
$5$ & & & & \multirow[t]{2}{*}{$0$} & $1$ & $P_4$\\
$6$ & & & & & $2$ & $X_0$\\
\cmidrule(l){3-7}
$7$ & & \multirow[t]{3}{*}{No}
 & \multirow[t]{2}{*}{Yes}
 & \multirow[t]{2}{*}{$0$} & $1$ & $\RP^2\times S^2$\\
$8$ & & & & & $2$ & $X_T$\\
\cmidrule(l){4-7}
$9$ & & & No & $0$ & $1$ & $\RP^4\#\CP^2$\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Exhaustion and realization of the nine cases]
\label{cor:stable-nine-cases}
Every stable TOP type containing a closed connected smooth
four-manifold belongs to exactly one of Cases~1--9 of
Table~\ref{tab:stable-B-cases}. Each case is realised by the
smooth example displayed in the table.
\end{corollary}
\begin{proof}
Orientability and the Stiefel--Whitney classes are topological
invariants: the Wu classes are determined by Steenrod squares and
mod-two Poincar\'e duality, and $w=\mathrm{Sq}(v)$
\cite[Section~11]{MS}. A homeomorphism also lifts to the universal covers and preserves
the pullbacks of these classes. Thus the vanishing of $w_2$ and
the spin condition on the universal cover are preserved by
homeomorphisms. These properties are also
unchanged by $H$-stabilisation, since $H$ is simply connected and spin.
The vanishing or nonvanishing of $\widehat B$ is independent of
the smooth representative by Corollary~\ref{cor:stable-fibre}.
Tangential $\Pin^+$ implies a spin universal cover, and in the
orientable case it is equivalent to spin. An orientable spin
manifold has nonzero $\widehat B$, whereas absence of a
$\Pin^+$ structure forces $\widehat B=0$.
Corollary~\ref{cor:stable-fibre} gives $1\le s_{\mathrm{st}}\le2$
and uniqueness for orientable manifolds and for manifolds with
nonspin universal cover. Theorem~\ref{thm:stable-exactly-two}
gives two classes in the remaining nonzero case. This exhausts
the nine rows. Their examples, including both values of
$s_{\mathrm{st}}$ in each zero branch, were established in
Sections~\ref{ss:stable-zero-cases} and~\ref{ss:affine-eta-zero}.
\end{proof}

The nine cases describe combinations of the displayed properties;
a case may contain many distinct stable TOP types.

\appendix

\section{Supplemental ball and cylinder calculations}
\label{sec:computation}

The identities $c^\dagger c=1$ and $P_0=cc^\dagger$ used for
one-handles and connected sums follow from
Lemma~\ref{hp:lem:neutral}. An independent exact contraction over
all $4^6$ cap and $4^{12}$ cylinder boundary labellings gives
$160$ and $25\,600$ nonzero coordinates, respectively.
The explicit cap formula, label multiplicities, cylinder
factorisation and normalisation checks are retained in
\emph{Supplementary computations}, Section~S.1, in~\cite{ExactSupplement}.
The same document records the detailed charged-cylinder and sign
checks, additional closed evaluations, and geometric and analytic
conventions. Appendix~\ref{sec:reproduction} indexes the programs
and distinguishes the closed proof inputs from these checks.

\section{The coefficient fields and their Galois groups}
\label{ss:galois}

For the fields in \eqref{ss:field}, put
$t=\sqrt2=u^2-1$, $q=D/2=\sqrt{2+t}$, and
$\mathbb F=\mathbb Q(D)=\mathbb Q(q)$. Then
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Field & Degree over $\mathbb Q$ & Galois group\\
\midrule
$\mathbb E=\mathbb Q(u,i)$ & $8$ & $D_8$\\
$\mathbb F=\mathbb Q(D)$ & $4$ & $C_4$\\
$\mathbb L=\mathbb E\mathbb F$ & $16$ &
$D_8\times_{C_2}C_4\cong(C_2\times C_2)\rtimes C_4$\\
\bottomrule
\end{tabular}
\end{center}
Here $D_8$ has order eight. Both maps in the fibre product are restriction
to $\mathbb Q(t)$. In the semidirect product, a generator of $C_4$ fixes
one nonidentity element of $C_2\times C_2$ and interchanges the other two.

Indeed, $u$ has irreducible polynomial $X^4-2X^2-1$:
translation by $1$ makes it Eisenstein at $2$. Its roots are
$\pm u,\pm i/u$, so $\mathbb E$ is its splitting field.
As $\mathbb Q(u)\subset\mathbb R$, adjoining $i$ doubles the degree.
The automorphisms $\rho(u)=i/u$, $\rho(i)=-i$ and complex conjugation
$\tau$ satisfy $\rho^4=\tau^2=1$ and $\tau\rho\tau=\rho^{-1}$.

The polynomial $X^4-4X^2+2$ of $q$ is Eisenstein at $2$.
The substitution $\sigma(q)=t/q$ defines an automorphism of order four,
since $\sigma(t)=-t$ and $\sigma^2(q)=-q$.
Thus $\mathbb F/\mathbb Q$ is cyclic quartic. Moreover,
$\mathbb E\cap\mathbb F=\mathbb Q(t)$. Otherwise the real field
$\mathbb F$ would equal $\mathbb E\cap\mathbb R=\mathbb Q(u)$,
which is not normal. This proves the degree and fibre-product description
of $\mathbb L$. The lift $(\rho,\sigma)$ splits the projection to $C_4$;
its conjugation action on the kernel
$\langle\rho^2,\tau\rangle\cong C_2\times C_2$ is the stated action.

Local coefficients, and contractions before multiplication by the
power of $D$, are written in the $\mathbb E$-basis
$1,u,u^2,u^3,i,iu,iu^2,iu^3$. Even powers of $D$ lie in $\mathbb E$,
since $D^{-2}=(3-u^2)/8$; odd powers require $\mathbb L$. By
Corollary~\ref{ss:value-field} the values of $B$ on closed manifolds
lie in $\mathbb F$.

\section{Computations}
\label{sec:reproduction}

The programs, inputs and outputs are in the supplement~\cite{ExactSupplement}.
All tensor contractions are exact in $\Z[\tfrac12,u,i]$, with
arbitrary-precision coefficients in the basis $u^ji^k$.
The category data are regenerated by exact algebraic arithmetic;
the cochain calculations are over $\F_2$.

\begingroup
\small
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.33\linewidth}p{\dimexpr.67\linewidth-2\tabcolsep\relax}@{}}
\toprule
Statement & Computation\\
\midrule
\endhead
\bottomrule
\endfoot
Category tables and coherence &
Regeneration from the $q$-Racah formula; comparison of all tables
used below; $2688$ pentagon entries and $224$ entries for each
hexagon, with unitarity and symmetry checks.
Directory \path{category/}.\\
Vector $c$ and tensor $P_0$ (independent check of
Lemma~\ref{hp:lem:neutral}) &
All $4^6$ and $4^{12}$ boundary labellings; $160$ and $25\,600$
nonzero entries. Directory \path{exact_cylinder/}.\\
Vanishing of the charged cylinder (Lemma~\ref{hp:lem:charged}) &
All $4^{12}$ boundary labellings, by two contractors.
Directory \path{eta_handle/charged_cylinder/}.\\
Local tensor with background $f$ &
Transcription of \cite[Eq.~(96)]{TKBB}, compared with the tensor of
\cite{Project} at $f=0$ and tested on all $1024$ pointed decorations,
all $16$ local $3$-cocycle patterns and all $11\,392$ prefactor
entries; also $64$ sampled coordinates of $3$--$3$ Pachner
identities, $63$ with $f\ne0$ and one with $f=0$.
Directory \path{eta_handle/}.\\
Two-handle pieces and the optional sign check
(Remark~\ref{rem:extending-phase}) &
Staircase triangulations, relative cochain complexes, and the
projection calculation of the extending phase.
Directories \path{eta_handle/} and \path{reference_checks/}.\\
$B(S^2\times S^2)=2$ (Proposition~\ref{cal:product}) &
Recorded reduction of the $48$-pentachoron double of $V_0$ to $X_H$,
with each move checked by Regina; contraction of $X_H$.
Directory \path{reference_checks/}.\\
$B(\RP^4)=2/D$ (Proposition~\ref{cal:rp4}) &
Contraction of the four-pentachoron triangulation $X_R$ for two
branchings; reconstruction of the cross-polytope quotient and its
two edge collapses. Directory \path{reference_checks/}.\\
Closed sphere and cylinder values
(Section~\ref{sec:references}) and additional closed evaluations &
Direct closed contractions, including the double of a pentachoron
and the double of the staircase $S^3$ cylinder; also the double of
$U$, twisted cylinders and additional small manifolds.
Directory \path{reference_checks/}.\\
\end{longtable}
\endgroup

The relations $u_0+s\,u_1=v$ and $P_0=cc^\dagger$ follow from
the positive Gram arguments in Proposition~\ref{hp:prop:gram} and
Lemma~\ref{hp:lem:neutral}. The general Pachner and gauge identities
for $f\ne0$ are standing input from~\cite{TKBB};
the sampled decorated-move checks are not an exhaustive verification.

From the supplement root, run
\begin{center}
\texttt{python3 reproduce\_eta\_paper.py}.
\end{center}
The requirements are Python with SymPy, mpmath and Regina~7.4.1,
a C++17 compiler, and GMP. The README lists the individual commands,
expected outputs and stored certificates. The driver runs serially,
rebuilds the contractors and records its summary in
\path{results/reproduction_summary.json}.

The coordinate calculations and further closed evaluations appear
in \emph{Supplementary computations}, Sections~S.1--S.4,
in~\cite{ExactSupplement}. The closed cylinder double supplying
$B(S^1\times S^3)=1$ is a proof input; the other additional
evaluations are consistency checks. The census values below are
application data.

\section{Application to the nonorientable census}
\label{sec:census-application}

\subsection{Source report, census counts and classical data}
\label{sec:census25-source}
\label{sec:census25-classical}

The source for the computational assertions in this appendix is
the report originally named \texttt{census-25-rows(4).txt}, with
snapshot 2~December~2026, 10:04:52~CST~\cite{CensusSnapshot}.
An unchanged copy is included as \path{census/census-25-rows.txt}
in the computational supplement~\cite{ExactSupplement}, together
with its SHA-256 checksum and the table-consistency checks.
It records calculations on the nonorientable census through six
pentachora, using the Dim4Census files at commit
\texttt{169477294dd7}~\cite{Dim4Census}. For the census framework
and software, see also~\cite{BurkeBurtonSpreer}; the census in that paper concerns orientable manifolds, whereas the
nonorientable counts used here are those of the pinned repository
and this report.
The census supplies the triangulations, reference labels and
realisation counts. The report separately records the local
search components, classical profiles, exact state sums and
their computational provenance.
Tables~\ref{tab:census25-counts}, \ref{tab:census25-profiles}
and~\ref{tab:census25-models} use the same consecutive row numbers
$1,\ldots,25$. The systematic order groups the manifolds by $w_2$
and by the spin condition on the universal cover, as displayed in
Table~\ref{tab:census25-profiles}. These numbers are used throughout
this appendix, including Table~\ref{tab:census25-eta}. The
correspondence with the source report is recorded in the computational
supplement. The separate \emph{stable case} always means a row of
Table~\ref{tab:stable-B-cases}.

The source contains
\[
 60\,413=2+183+60\,228
\]
triangulations with two, four and six pentachora, arranged in
$25$ labelled rows. Its latest saved searches give $31$
extended PL-search groups and $3190$ ordinary Pachner-search
groups. Each union in either search is supported by a replayed
path. The extended search also permits Regina's legal $2$--$0$
moves and edge collapses. A count of one therefore certifies
that all inputs in the row are PL connected; a larger count
is only an upper bound on the number of PL types in that row.
Twenty-three rows have one extended PL-search group. Row~1 has
six groups, and row~25 has two.

The report records completed direct number-field contractions
in $17$ rows. Their values are shown in $B_{\rm PL}$ in
Table~\ref{tab:census25-counts}. The separately recorded
characteristic-class data give $w_2\ne0$ in rows~21 and~23,
so Theorem~\ref{thm:eta} gives two further exact zeros.
Thus $19$ rows have an established intrinsic $B$-value, and
the six rows~6 and~9--13 remain pending. There are nine rows with
nonzero computed $B$, containing $57\,874$ triangulations;
the six pending rows contain ten triangulations.
Throughout, put
\[
 r=2/D=\sqrt{(2-\sqrt2)/2}.
\]
For a direct entry, the $B$ and $B_{\rm PL}$ columns record
the same completed calculation. In row~21 the report's
headline zero is marked as model-based; the zero used here
instead follows from its independently recorded $w_2\ne0$.
The direct contractions in rows~21 and~23 are still pending.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.04}
\caption{The reported census snapshot and its consequences.
Rows are numbered consecutively in the systematic order of
Table~\ref{tab:census25-profiles}.
$n_j$ counts inputs with $j$ pentachora; the two group columns
count the saved extended PL and ordinary Pachner search components.
$B_{\rm PL}$ records a completed direct number-field contraction;
a dash means that it is pending. The column $B$ also includes the
zeros deduced from $w_2\ne0$ in rows~21 and~23. The final two columns
give the stable case in Table~\ref{tab:stable-B-cases} and
$s_{\mathrm{st}}$, the number of unmarked stable smooth classes
over an input's stable TOP type
(Definition~\ref{def:stable-smooth-fibre}); alternatives are those
not resolved by the recorded data. For row~4, nonvanishing also follows
from bordism parity, as explained in
Section~\ref{sec:census25-eta-spectra}.}
\label{tab:census25-counts}
\begin{tabular}{@{}rrrrrrrcccc@{}}
\toprule
Row & $n_2$ & $n_4$ & $n_6$ & Total & \shortstack{PL\\groups} & \shortstack{Pachner\\groups} & $B_{\rm PL}$ & $B$ & \shortstack{Stable\\case} & $s_{\mathrm{st}}$\\
\midrule
\addlinespace[3pt]
\multicolumn{11}{@{}l}{\textit{I. $w_2(M)=0$}}\\*
1 & 0 & 61 & 28753 & 28814 & 6 & 2281 & $r$ & $r$ & $4$ & $2$\\
2 & 0 & 0 & 100 & 100 & 1 & 15 & $-\sqrt2$ & $-\sqrt2$ & $4$ & $2$\\
3 & 0 & 0 & 63 & 63 & 1 & 19 & $2$ & $2$ & $4$ & $2$\\
4 & 0 & 0 & 25 & 25 & 1 & 1 & $r$ & $r$ & $4$ & $2$\\
5 & 2 & 115 & 28657 & 28774 & 1 & 409 & $1$ & $1$ & $4$ & $2$\\
6 & 0 & 0 & 1 & 1 & 1 & 1 & \textemdash & \textemdash & $4,5,6$ & $1\text{ or }2$\\
7 & 0 & 0 & 44 & 44 & 1 & 7 & $r^2$ & $r^2$ & $4$ & $2$\\
8 & 0 & 1 & 29 & 30 & 1 & 1 & $1$ & $1$ & $4$ & $2$\\
9 & 0 & 0 & 2 & 2 & 1 & 1 & \textemdash & \textemdash & $4,5,6$ & $1\text{ or }2$\\
10 & 0 & 0 & 3 & 3 & 1 & 1 & \textemdash & \textemdash & $4,5,6$ & $1\text{ or }2$\\
11 & 0 & 0 & 2 & 2 & 1 & 1 & \textemdash & \textemdash & $4,5,6$ & $1\text{ or }2$\\
12 & 0 & 0 & 1 & 1 & 1 & 1 & \textemdash & \textemdash & $4,5,6$ & $1\text{ or }2$\\
13 & 0 & 0 & 1 & 1 & 1 & 1 & \textemdash & \textemdash & $4,5,6$ & $1\text{ or }2$\\
14 & 0 & 0 & 20 & 20 & 1 & 2 & $r$ & $r$ & $4$ & $2$\\
15 & 0 & 0 & 4 & 4 & 1 & 3 & $-\sqrt2$ & $-\sqrt2$ & $4$ & $2$\\
\addlinespace[3pt]
\multicolumn{11}{@{}l}{\textit{II. $w_2(M)\ne0$; universal cover spin}}\\*
16 & 0 & 0 & 159 & 159 & 1 & 27 & $0$ & $0$ & $7$ & $1$\\
17 & 0 & 2 & 757 & 759 & 1 & 8 & $0$ & $0$ & $7$ & $1$\\
18 & 0 & 1 & 44 & 45 & 1 & 1 & $0$ & $0$ & $7,8$ & $1\text{ or }2$\\
19 & 0 & 1 & 30 & 31 & 1 & 1 & $0$ & $0$ & $7,8$ & $1\text{ or }2$\\
20 & 0 & 0 & 4 & 4 & 1 & 3 & $0$ & $0$ & $7$ & $1$\\
21 & 0 & 0 & 4 & 4 & 1 & 1 & \textemdash & $0$ & $7$ & $1$\\
\addlinespace[3pt]
\multicolumn{11}{@{}l}{\textit{III. Universal cover nonspin}}\\*
22 & 0 & 0 & 221 & 221 & 1 & 69 & $0$ & $0$ & $9$ & $1$\\
23 & 0 & 0 & 11 & 11 & 1 & 1 & \textemdash & $0$ & $9$ & $1$\\
24 & 0 & 2 & 1289 & 1291 & 1 & 332 & $0$ & $0$ & $9$ & $1$\\
25 & 0 & 0 & 4 & 4 & 2 & 3 & $0$ & $0$ & $9$ & $1$\\
\midrule
Total & 2 & 183 & 60228 & 60413 & 31 & 3190 & & & & \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Classical profiles and cover tests.}
Write $M_j$ for a representative of row $j$, $M^+$
for its orientation double cover, and $\widetilde M$ for its
universal cover. Table~\ref{tab:census25-profiles} transcribes
the report's base cohomology, cup-pairing, Wu and finite-cover
data. Here $H^i=H^i(M;\Z)$, $q_2$ is the full mod-two middle
pairing, and $Q(M^+)$ is the integral form on the free part.
We use
\[
 \mathsf H=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \mathsf O=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix}_{\F_2},
\]
with $I_n$ the identity pairing over $\F_2$.
The Pin symbols $+$, $-$, $\pm$ and ``none'' record the
existence of tangential $\Pin^+$, $\Pin^-$, both, or neither.
All bases are nonorientable. The report computes the Wu
pairings from the mod-two cup products, using
\[
 \langle w_2x,[M]\rangle
 =\langle x^2+w_1^2x,[M]\rangle
 \quad\text{for every }x\in H^2(M;\F_2).
\]
It computes the orientation covers directly from the input
triangulations. Vanishing of their free integral forms does
not alone imply spin: rows~17 and~21 have $Q(M^+)=0$ but
nonalternating full mod-two pairing $I_2$.

\begin{table}[htbp]
\centering\scriptsize
\setlength{\tabcolsep}{1.8pt}
\renewcommand{\arraystretch}{0.94}
\caption{Classical profiles from the source report, in the same order
and with the same numbering as Table~\ref{tab:census25-counts}.
Only the spin condition is retained
for the universal cover; its intrinsic justification is given in the
text. The matching profile pairs are rows~2/3 and~22/23.}
\label{tab:census25-profiles}
\begin{tabular}{@{}rrlcccccccccc@{}}
\toprule
Row & $\chi$ & $\pi_1(M)$ & $H^1$ & $H^2$ & $H^3$ & $q_2(M)$ & $w_1^2$ & $w_2$ & Pin & $Q(M^+)$ & $q_2(M^+)$ & $\widetilde M$ spin\\
\midrule
\addlinespace[3pt]
\multicolumn{13}{@{}l}{\textit{I. $w_2(M)=0$}}\\*
$1$ & $1$ & $C_{2}$ & $0$ & $C_{2}$ & $0$ & $I_1$ & $\ne0$ & $0$ & $+$ & $0$ & $0$ & $\mathrm{yes}$\\
$2$ & $2$ & $C_{2}$ & $0$ & $C_{2}\oplus \Z$ & $0$ & $I_2$ & $\ne0$ & $0$ & $+$ & $\mathsf H$ & $J$ & $\mathrm{yes}$\\
$3$ & $2$ & $C_{2}$ & $0$ & $C_{2}\oplus \Z$ & $0$ & $I_2$ & $\ne0$ & $0$ & $+$ & $\mathsf H$ & $J$ & $\mathrm{yes}$\\
$4$ & $1$ & $C_{6}$ & $0$ & $C_{6}$ & $0$ & $I_1$ & $\ne0$ & $0$ & $+$ & $0$ & $0$ & $\mathrm{yes}$\\
$5$ & $0$ & $\Z$ & $\Z$ & $0$ & $0$ & $0$ & $0$ & $0$ & $\pm$ & $0$ & $0$ & $\mathrm{yes}$\\
$6$ & $0$ & $C_{5} \rtimes_{2} \Z$ & $\Z$ & $0$ & $0$ & $0$ & $0$ & $0$ & $\pm$ & $0$ & $0$ & $\mathrm{yes}$\\
$7$ & $0$ & $C_{2}*C_{2}$ & $0$ & $C_{2}\oplus C_{2}$ & $\Z$ & $I_2$ & $\ne0$ & $0$ & $+$ & $0$ & $0$ & $\mathrm{yes}$\\
$8$ & $0$ & $C_{4}\mathop{*}_{C_2}C_{4}$ & $0$ & $C_{2}\oplus C_{4}$ & $\Z$ & $J$ & $0$ & $0$ & $\pm$ & $0$ & $J$ & $\mathrm{yes}$\\
$9$ & $0$ & $C_{6}\mathop{*}_{C_3}C_{6}$ & $0$ & $C_{2}\oplus C_{6}$ & $\Z$ & $I_2$ & $\ne0$ & $0$ & $+$ & $0$ & $0$ & $\mathrm{yes}$\\
$10$ & $0$ & $C_{8}\mathop{*}_{C_4}C_{8}$ & $0$ & $C_{2}\oplus C_{8}$ & $\Z$ & $J$ & $0$ & $0$ & $\pm$ & $0$ & $J$ & $\mathrm{yes}$\\
$11$ & $0$ & $C_{8}\mathop{*}_{C_4}Q_8$ & $0$ & $C_{2}\oplus C_{4}$ & $\Z$ & $I_2$ & $\ne0$ & $0$ & $+$ & $0$ & $J$ & $\mathrm{yes}$\\
$12$ & $0$ & $Q_8\mathop{*}_{C_4}Q_8$ & $0$ & $C_{2}\oplus C_{2}\oplus C_{2}$ & $C_{2}\oplus \Z$ & $I_4$ & $\ne0$ & $0$ & $+$ & $0$ & $J$ & $\mathrm{yes}$\\
$13$ & $0$ & $C_{10}\mathop{*}_{C_5}C_{10}$ & $0$ & $C_{2}\oplus C_{10}$ & $\Z$ & $I_2$ & $\ne0$ & $0$ & $+$ & $0$ & $0$ & $\mathrm{yes}$\\
$14$ & $-1$ & $C_{2}*\Z$ & $\Z$ & $C_{2}$ & $\Z$ & $I_1$ & $\ne0$ & $0$ & $+$ & $0$ & $0$ & $\mathrm{yes}$\\
$15$ & $0$ & $C_{2}*\Z$ & $\Z$ & $C_{2}\oplus \Z$ & $\Z$ & $I_2$ & $\ne0$ & $0$ & $+$ & $\mathsf H$ & $J$ & $\mathrm{yes}$\\
\addlinespace[3pt]
\multicolumn{13}{@{}l}{\textit{II. $w_2(M)\ne0$; universal cover spin}}\\*
$16$ & $2$ & $C_{2}$ & $0$ & $C_{2}\oplus \Z$ & $0$ & $J$ & $\ne0$ & $\ne0$ & $-$ & $\mathsf H$ & $J$ & $\mathrm{yes}$\\
$17$ & $1$ & $C_{4}$ & $0$ & $C_{4}$ & $0$ & $I_1$ & $0$ & $\ne0$ & $\text{none}$ & $0$ & $I_2$ & $\mathrm{yes}$\\
$18$ & $0$ & $C_{2}\times \Z$ & $\Z$ & $C_{2}$ & $C_{2}$ & $I_2$ & $0$ & $\ne0$ & $\text{none}$ & $0$ & $J$ & $\mathrm{yes}$\\
$19$ & $0$ & $C_{4}\mathop{*}_{C_2}C_{4}$ & $0$ & $C_{2}\oplus C_{4}$ & $\Z$ & $I_2$ & $0$ & $\ne0$ & $\text{none}$ & $0$ & $J$ & $\mathrm{yes}$\\
$20$ & $0$ & $C_{2}*\Z$ & $\Z$ & $C_{2}\oplus \Z$ & $\Z$ & $J$ & $\ne0$ & $\ne0$ & $-$ & $\mathsf H$ & $J$ & $\mathrm{yes}$\\
$21$ & $0$ & $C_{2}*C_{4}$ & $0$ & $C_{2}\oplus C_{4}$ & $\Z$ & $I_2$ & $\ne0$ & $\ne0$ & $\text{none}$ & $0$ & $I_2$ & $\mathrm{yes}$\\
\addlinespace[3pt]
\multicolumn{13}{@{}l}{\textit{III. Universal cover nonspin}}\\*
$22$ & $2$ & $C_{2}$ & $0$ & $C_{2}\oplus \Z$ & $0$ & $I_2$ & $\ne0$ & $\ne0$ & $\text{none}$ & $\mathsf O$ & $I_2$ & $\mathrm{no}$\\
$23$ & $2$ & $C_{2}$ & $0$ & $C_{2}\oplus \Z$ & $0$ & $I_2$ & $\ne0$ & $\ne0$ & $\text{none}$ & $\mathsf O$ & $I_2$ & $\mathrm{no}$\\
$24$ & $1$ & $\Z$ & $\Z$ & $\Z$ & $0$ & $I_1$ & $0$ & $\ne0$ & $\text{none}$ & $\mathsf O$ & $I_2$ & $\mathrm{no}$\\
$25$ & $0$ & $C_{2}*\Z$ & $\Z$ & $C_{2}\oplus \Z$ & $\Z$ & $I_2$ & $\ne0$ & $\ne0$ & $\text{none}$ & $\mathsf O$ & $I_2$ & $\mathrm{no}$\\
\bottomrule
\end{tabular}
\end{table}

The universal-cover spin entries use only the following
consequences of the recorded data. A $\Pin^+$ structure on
the base pulls back to spin. For rows~16 and~18--20, the
computed orientation cover is spin. In row~17 a further
finite cover is computed to be simply connected with even form;
in row~21 the
report records a further connected double cover of $M^+$
with alternating mod-two pairing. These give spin universal
covers in the remaining non-$\Pin^+$ cases.
For rows~22 and~23 the orientation covers are already simply
connected with odd forms, hence the universal covers are
nonspin.

For rows~24 and~25, the recorded orientation-cover groups are
$\Z$ and a free group of rank two, respectively, and both
have odd intersection form. Since these groups have
$H_2(B\pi;\Z)=0$, the Hopf exact sequence makes an odd-square
homology class spherical. Its representing sphere lifts to
the universal cover and detects nonzero $w_2$ there.
This is the report's intrinsic argument for row~25 and the
same deduction from its recorded data for row~24.
The binary spin entries therefore do not require the
model-based descriptions of full infinite-cover forms.

The report also compares all remaining extended search groups
in rows~1 and~25. In row~1 it checks a representative of the
large group and every input in the five smaller groups; in
row~25 it checks all four inputs. The base and finite-cover
profiles agree within each row. The exact state sums cover
every remaining group as described below. Matching profiles
and values do not by themselves supply the still missing PL
paths between these groups.

\subsection{Bordism parity, exact evaluations and phase multisets}
\label{sec:census25-eta-spectra}
\label{sec:census25-verification}

The bordism formula can establish nonvanishing from
classical data before the state sum is evaluated.
This argument uses characteristic-number parity and the
torsor of structures, with no analytic eta calculation.

\begin{lemma}[Nonvanishing from bordism parity]
\label{lem:census25-eta-nonzero}
Let $M$ be a closed connected nonorientable PL four-manifold
such that $w_2(M)=0$, $\dim_{\F_2}H^1(M;\F_2)=1$ and
$\chi(M)$ is odd. Then
\[
 \widehat B(M)\in
 \{\pm\cos(\pi/8),\ \pm\cos(3\pi/8)\},
\]
and in particular $B(M)\ne0$.
\end{lemma}
\begin{proof}
The set of tangential $\Pin^+$ structures is a torsor for
$H^1(M;\F_2)$ and therefore has exactly two elements.
Since $w_1(M)\ne0$, they are $\xi$ and $\xi+w_1(M)$.
Their bordism coordinates are opposite by \eqref{eq:pin-inverse}.
Putting $k=\kappa(M,\xi)\in\Z/16$, equations
\eqref{eq:Bhat} and \eqref{eq:bordism-parity} give
\[
 \widehat B(M)=\cos(3\pi k/8),\qquad
 k\equiv\chi(M)\equiv1\pmod2.
\]
Multiplication by $3$ permutes the odd residues modulo $16$,
so the possible cosine values are precisely the four
displayed nonzero numbers.
\end{proof}

The hypothesis that there are exactly two $\Pin^+$ structures
is used here: parity alone does not exclude cancellation
between several inverse pairs. The criterion establishes
nonvanishing but does not select a sign or an exact value.

\paragraph{Completed evaluations and their scope.}
The completed direct rows are 1--5, 7, 8, 14--20, 22, 24 and~25.
The source report records the original source-line identifiers,
the retriangulation paths where used, the normalisation
powers, and locations of the raw number-field records.
The evaluations extend within a saved PL-search group along
the replayed paths. The additional audits of rows~1 and~25
establish the stated value in every remaining group of those
rows. Hence the values in Table~\ref{tab:census25-counts}
apply to all inputs in each completed row.

For row~1, the report records two independent exact engines
on one four-pentachoron input from the large group and all
$19$ inputs in the five smaller groups. The normalised raw
values are
\[
 D^{-7}(768+1792u^2)
 =D^{-5}(64+128u^2)=2/D=r,
 \qquad u^2=1+\sqrt2.
\]
Thus all six groups have the same positive value. For row~25,
each of the four original inputs gives the zero coefficient
vector, with normalisation $D^{-10}$, covering both groups.

\paragraph{Application to row~4 and its exact evaluation.}
The recorded classical profile in
Table~\ref{tab:census25-profiles} gives
\[
 \chi(M_{4})=1,\qquad \pi_1(M_{4})=C_6,\qquad
 w_2(M_{4})=0.
\]
In particular,
$H^1(M_{4};\F_2)=\operatorname{Hom}(C_6,\F_2)\cong\F_2$.
Lemma~\ref{lem:census25-eta-nonzero} therefore gives
$\widehat B(M_{4})\ne0$ from these data alone.
By Theorem~\ref{thm:stable-exactly-two}, this already assigns
row~4 to Case~4, with exactly two stable smooth
classes over its stable TOP type. This conclusion uses
neither a state-sum evaluation nor an identification with
the proposed $R(6)$ model.

The completed direct evaluation fixes the exact value.
The report records completion on 30~November~2026 at
18:31:33~CST, with all $4222$ slices committed and an empty
frontier. Its exact raw sum is
\[
 1900544+4587520u^2=2D^{12}.
\]
The normalisation $D^{-13}$ therefore gives
\[
 B(M_{4})=2/D=r,\qquad
 \widehat B(M_{4})=r/\sqrt2=\cos(3\pi/8).
\]
This selects one of the four values permitted by bordism parity
and determines the bordism pair $\{1,-1\}$ modulo $16$.
The analytic comparison then gives the reduced eta pair
$\{1/8,-1/8\}$ modulo $2$,
as verified in Proposition~\ref{prop:census25-spectra} below.
The report records replay of the $20$-move PL path from the
six-pentachoron source input to the contracted
$14$-pentachoron triangulation, and of the $24$ ordinary
bridges joining all $25$ inputs of the row. This establishes
the exact value on the whole row, independently of
its proposed smooth-model name.

\paragraph{The documented cut-and-cap check in row~15.}
The report gives both direct contractions and an additional
geometric check on the actual inputs. Cutting each of the
four triangulations along a regular level of a map to the
circle gives a connected manifold with two boundary
components, each recognised as a $3$-sphere. After capping
by balls and simplifying, the resulting triangulations are
connected by recorded PL paths to the contracted input in
row~2. Restoring the handle multiplies $B$ by the
unit value of either $S^3$-bundle over $S^1$, and hence gives
$B=-\sqrt2$ on all four inputs. The report separately records
direct contractions from source lines~1 and~4, both with
raw coefficient vector
\[
 (-18350080,0,-44302336,0,0,0,0,0)
\]
and normalisation $D^{-14}$, again giving $-\sqrt2$.
Its replayed $186$-move bridge places all four inputs in
one extended PL-search group.

\paragraph{Pending evaluations.}
Rows~6 and~9--13 have no completed intrinsic state-sum value in
the source snapshot. The recorded partial slices and
proposed-model values are not used to fill these entries.
The finite-cover computations used for the classical
profiles above do not supply an eta-transfer evaluation
of these six rows. Rows~21 and~23 likewise have no completed
direct contraction, but their intrinsic zeros follow from
the recorded $w_2\ne0$. These distinctions account for
all entries of the two $B$ columns.

\begin{proposition}[Phase multisets from the reported exact values]
\label{prop:census25-spectra}
The completed nonzero values in rows
$1,2,3,4,5,7,8,14,15$, together with their recorded
Euler characteristics and first mod-two Betti numbers,
determine the nine complete bordism phase multisets in
Table~\ref{tab:census25-eta}, equivalently the reduced eta
phase multisets by \eqref{eq:eta-comparison}.
The ten rows with $w_2\ne0$ have no tangential $\Pin^+$
structures and hence empty multisets. The nonempty
multisets of rows~6 and~9--13 remain undetermined here.
\end{proposition}

\begin{table}[htbp]
\centering\small
\caption{The nine nonempty eta phase multisets recovered from the
completed exact state sums and recorded classical profiles.
Here $\mathcal E_+(M)=\{\omega^{\kappa(M,\xi)}:\xi\in\Pin^+(M)\}
=\{e^{\pi i\eta_+(M,\xi)}:\xi\in\Pin^+(M)\}$,
$\zeta=e^{2\pi i/8}$, and $\omega=e^{\pi i/8}$.
The factor $\omega$ multiplies every entry in the corresponding row.
Row numbers agree with Tables~\ref{tab:census25-counts}
and~\ref{tab:census25-profiles}.}
\label{tab:census25-eta}
\begin{tabular}{@{}rc@{}}
\toprule
Row & Eta phases $\mathcal E_+(M)$\\
\midrule
1 & $\omega\{1,\zeta^7\}$\\
2 & $\{\zeta,\zeta^7\}$\\
3 & $\{1,1\}$\\
4 & $\omega\{1,\zeta^7\}$\\
5 & $\{1,1\}$\\
7 & $\{1,1,\zeta,\zeta^7\}$\\
8 & $\{1,1,i,-i\}$\\
14 & $\omega\{1,1,\zeta^7,\zeta^7\}$\\
15 & $\{\zeta,\zeta,\zeta^7,\zeta^7\}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Twisting by $w_1\ne0$ pairs the $\Pin^+$ structures with
opposite bordism coordinates. Write $k_j=\kappa(M,\xi_j)\in\Z/16$
for one member of each pair. Theorem~\ref{thm:eta} and
\eqref{eq:bordism-parity} give
\[
 \widehat B(M)=\sum_j\cos(3\pi k_j/8),\qquad
 k_j\equiv\chi(M)\pmod2.
\]
Rows~1--5 have two structures. Their
computed cosine values determine the inverse pairs uniquely,
as in Section~\ref{sec:exact}. In particular, the exact
value $r$ in row~4 gives the bordism pair $\{1,-1\}$,
and hence the reduced eta pair $\{1/8,-1/8\}$.

Rows~7, 8, 14 and~15 have four structures.
For even $\chi$, the possible individual cosine values are
$\{1,0,-1,1/\sqrt2,-1/\sqrt2\}$.
The values $r^2=1-1/\sqrt2$, $1$ and $-\sqrt2$ in
rows~7, 8 and~15 uniquely give, respectively, the pairs
\[
 (1,-1/\sqrt2),\qquad (1,0),\qquad
 (-1/\sqrt2,-1/\sqrt2).
\]
For row~14, $\chi=-1$ and the possible cosine values are
$\{\pm a,\pm b\}$, with
\[
 a=\cos(3\pi/8)=r/\sqrt2,\qquad
 b=\cos(\pi/8)=D/4.
\]
Since $\widehat B=\sqrt2r=2a$ and $b/a=1+\sqrt2$ is
irrational, both terms are $a$. These possibilities give
the displayed multisets. Finally, $w_2\ne0$ makes the
set of tangential $\Pin^+$ structures empty.
\end{proof}

Rows~2 and~3 have matching recorded classical profiles
but distinct exact state sums:
\[
 B(M_{2})=-\sqrt2,\qquad B(M_{3})=2,
 \qquad B(M_{2})^2=2\ne4=B(M_{3})^2.
\]
Since their group is $C_2$ and $w_2=0$,
Corollary~\ref{cor:all-c2-square} distinguishes their
homotopy and TOP types without identifying either with
the source's named model. Rows~22 and~23 also have matching
recorded profiles, but their value $B=0$ supplies no
such distinction.

\subsection{Stable smooth consequences of the recorded data}
\label{sec:census25-stable}

The results of Section~\ref{sec:stable-B} apply to the
reported representatives and to all inputs reached by the
certified PL paths in the source record. Their application
uses the computed profiles and completed values above,
without a proposed smooth-model identification.

\begin{proposition}[Assignment using the supplied computation report]
\label{prop:census-nine-cases}
The rows have the following assignments to
Table~\ref{tab:stable-B-cases}:
\[
\begin{array}{c|c|c}
\text{Rows}&\text{Stable case}&s_{\mathrm{st}}\\ \hline
1\text{--}5,7,8,14,15&4&2\\
6,9\text{--}13&4,5\text{ or }6&1\text{ or }2\\
16,17,20,21&7&1\\
18,19&7\text{ or }8&1\text{ or }2\\
22\text{--}25&9&1
\end{array}
\]
A list records alternatives not distinguished by the
available results for that row. In particular,
the six pending $\Pin^+$ rows are not assigned a nonzero
$B$-value from their model labels.
\end{proposition}
\begin{proof}
The nine completed nonzero values give stable Case~4 by
Theorem~\ref{thm:stable-exactly-two}. For row~4,
the classical profile and Lemma~\ref{lem:census25-eta-nonzero}
already give this assignment independently of the exact
evaluation. Rows~6 and~9--13 have
$w_2=0$, but their values remain pending, so their
possibilities are Cases~4, 5 and~6. The intrinsically
justified nonspin universal covers in rows~22--25 give stable Case~9 by
Corollary~\ref{cor:stable-fibre}.

Rows~16--21 have spin universal cover
and no tangential $\Pin^+$ structure. Their possible
stable cases are therefore $7$ and $8$.
For rows~16 and~17 the groups are cyclic, $C_2$ and
$C_4$, respectively. A stably exotic pair with cyclic
fundamental group must admit tangential $\Pin^+$
structures~\cite[Corollary~1.4]{KasprowskiPowell}.
Thus these two rows have $s_{\mathrm{st}}=1$.

For rows~20 and~21, let $c:M\to B\pi$ be the classifying
map. The spin universal cover gives unique classes
\[
 w\in H^1(B\pi;\F_2),\qquad
 \tau\in H^2(B\pi;\F_2),\qquad
 c^*w=w_1(TM),\quad c^*\tau=w_2(TM),
\]
where $c^*$ is injective in degree two. The second class
of the normal $1$-type is $v=\tau+w^2$.
The necessary condition $w^3=wv$ for stable exotica
in~\cite[Theorem~A(i)]{KasprowskiPowell} is equivalent to
\begin{equation}\label{eq:census-group-cup-obstruction}
 w\tau=0\quad\text{in }H^3(B\pi;\F_2).
\end{equation}
A nonzero product therefore implies $s_{\mathrm{st}}=1$.

In row~20, $\pi=C_2*\Z$ and
$H^2(B\pi;\F_2)$ is generated by $x^2$ from the
$C_2$ factor. The recorded nonzero $w_1^2$ and $w_2$
force
\[
 w|_{C_2}=x,\qquad \tau|_{C_2}=x^2,
 \qquad (w\tau)|_{C_2}=x^3\ne0.
\]
Hence this row belongs to stable Case~7.

In row~21, $\pi=C_2*C_4$. Write
\[
 H^*(BC_2;\F_2)=\F_2[x],\qquad
 H^*(BC_4;\F_2)=\F_2[u]\otimes\Lambda(t),
 \qquad |x|=|t|=1,\quad |u|=2.
\]
Since $t^2=0$, the recorded nonzero $w_1^2$ forces
$w|_{C_2}=x$. If $w|_{C_4}=0$, the orientation-cover
group would be $C_4*C_4$, with rational first Betti
number zero. This contradicts $\chi(M^+)=2\chi(M)=0$,
since then $\chi(M^+)=2+b_2(M^+;\Q)>0$.
Thus $w|_{C_4}=t$ and $w^2=x^2$ in
$H^2(B\pi;\F_2)=\langle x^2,u\rangle$.
The recorded absence of both tangential Pin structures
gives $\tau\notin\{0,x^2\}$, so $\tau|_{C_4}=u$ and
\[
 (w\tau)|_{C_4}=tu\ne0.
\]
Row~21 also belongs to stable Case~7.

For row~18, $\pi=C_2\times\Z$ and
$H^*(B\pi;\F_2)=\F_2[x]\otimes\Lambda(y)$, with
$|x|=|y|=1$. The map $c^*$ is an isomorphism in degree one
and injective in degree two. Since the recorded $b_2$ is $2$,
it is an isomorphism in degree two as well.
The recorded $w_1^2=0$ and nonorientability therefore force $w=y$.
Put $X=c^*x^2$ and $Z=c^*(xy)$. The degree-one Wu formula gives
\[
 X^2=c^*x^4=\mathrm{Sq}^1c^*x^3
       =w_1(M)c^*x^3=XZ,\qquad Z^2=0.
\]
Nondegeneracy of the intersection pairing forces its matrix
in this basis to be
$\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$,
of type $I_2$ as recorded. The degree-two Wu class is $v_2=Z$.
Since $w_1^2=0$, we obtain $w_2=Z$, hence
$\tau=xy$ and $w\tau=xy^2=0$.
Thus the necessary condition
\eqref{eq:census-group-cup-obstruction} holds for row~18;
this criterion cannot decide whether it belongs to Case~7 or~8.
Row~19 also remains undetermined between these cases.
\end{proof}

For distinguishing stable smooth classes over a fixed
stable TOP type, Case~4 is the branch in which the scalar
$\widehat B$ supplies a nontrivial distinction. For every
representative $M$ in one of the nine nonzero rows,
\[
 M\#11H\cong_{\TOP}M\#\mathrm{K3},\qquad
 \widehat B(M\#11H)=\widehat B(M),\qquad
 \widehat B(M\#\mathrm{K3})=-\widehat B(M).
\]
The two manifolds are not stably diffeomorphic.
More generally, for $N$ in the stable TOP type of $M$,
\[
 N\sim_{\mathrm{stDiff}}M
 \quad\Longleftrightarrow\quad
 \widehat B(N)=\widehat B(M).
\]
This describes the stable smooth fibre of the actual input.
It does not assert that both classes occur among the small
census triangulations or on the original unstabilised
TOP manifold.

\subsection{Reference labels and the scope of model comparisons}
\label{sec:census25-model-types}

Table~\ref{tab:census25-models} reproduces the reference labels
in the supplied report. They are included parenthetically
for orientation and are not hypotheses in the preceding
calculations. For rows~6 and~9--13, the report separately quotes
values for reference models from an earlier manuscript.
Those quoted values remain model information while the
actual contractions are pending. The additional zero
quoted for row~21 is its model-based headline value; the
intrinsic zero in Table~\ref{tab:census25-counts} instead
uses the recorded characteristic-class obstruction.

The report includes two specific comparisons from the
literature for the named models. The labels in rows~22 and~23 correspond to models with the same homotopy type
but different TOP types, distinguished by primitive
$\Pin^c$ Arf sets $\{\pm1\}$ and $\{\pm3\}$ modulo
eight. For the labels in rows~2 and~3 it records a
quadratic-function distinction on $\pi_2\otimes\F_2$.
The report explicitly does not compute these additional
invariants on the census triangulations. They are
therefore retained only as model comparisons; the actual
state sums in rows~2 and~3 already give the independent
distinction proved above.

One partial PL identification is explicitly recorded:
a replayed $16$-move path joins Regina's standard
$\RP^4$ to the representative of the large search group
in row~1. The five smaller groups also have
$B=+r$, but their PL identification with that model is
left open in the report. These qualifications are
compatible with the stable smooth conclusions, which
do not require those missing PL paths.

\clearpage
\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.1}
\caption{Reference labels supplied in the report, with the same row
order and numbering as Tables~\ref{tab:census25-counts}
and~\ref{tab:census25-profiles}, and displayed only parenthetically. $\operatorname{MT}$ abbreviates a mapping-torus
label. The final column quotes the report's separate model values
for rows~6 and~9--13 and its model-only zero for row~21; a dash means
that no separate model value is reproduced here. These entries
are not evaluations on the census triangulations.}
\label{tab:census25-models}
\begin{tabular}{@{}rlc@{}}
\toprule
Row & (Reported model label) & (Quoted model $B$)\\
\midrule
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\textit{I. $w_2(M)=0$}}\\*
1 & $(\RP^4)$ & \textemdash\\
2 & $(\RP^4\#_{S^1}\RP^4)$ & \textemdash\\
3 & $(S(2\gamma\oplus\R))$ & \textemdash\\
4 & $(R(6))$ & \textemdash\\
5 & $(S^3\widetilde\times S^1)$ & \textemdash\\
6 & $(\operatorname{MT}(L(5,2)))$ & $(1)$\\
7 & $(\RP^4\#\RP^4)$ & \textemdash\\
8 & $(D_+(L(4,1)\widetilde\times I))$ & \textemdash\\
9 & $(D(L(6,1)\widetilde\times I))$ & $(1+1/\sqrt2)$\\
10 & $(D(L(8,3)\widetilde\times I))$ & $(2)$\\
11 & $((L(8,3)\widetilde\times I)\cup(S^3/Q_8\widetilde\times I))$ & $(2)$\\
12 & $(D(S^3/Q_8\widetilde\times I))$ & $(3)$\\
13 & $(D(L(10,3)\widetilde\times I))$ & $(1+1/\sqrt2)$\\
14 & $(\RP^4\#(S^3\times S^1))$ & \textemdash\\
15 & $((\RP^4\#_{S^1}\RP^4)\#(S^3\times S^1))$ & \textemdash\\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\textit{II. $w_2(M)\ne0$; universal cover spin}}\\*
16 & $(\RP^2\times S^2)$ & \textemdash\\
17 & $((S^2\times S^2)/((x,y)\sim(-y,x)))$ & \textemdash\\
18 & $(\operatorname{MT}(\RP^3))$ & \textemdash\\
19 & $(D_-(L(4,1)\widetilde\times I))$ & \textemdash\\
20 & $((\RP^2\times S^2)\#(S^3\times S^1))$ & \textemdash\\
21 & $(\RP^4\#((S^2\times S^2)/((x,y)\sim(-y,x))))$ & $(0)$\\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\textit{III. Universal cover nonspin}}\\*
22 & $(\RP^4\#\CP^2)$ & \textemdash\\
23 & $({}^\star\RP^4\#{}^\star\CP^2)$ & \textemdash\\
24 & $((S^3\widetilde\times S^1)\#\CP^2)$ & \textemdash\\
25 & $(\RP^4\#(S^3\times S^1)\#\CP^2)$ & \textemdash\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Acknowledgements}
The author is especially grateful to Rhuaidi Antonio Burke and
Benjamin A.\ Burton for making their nonorientable four-manifold
census available to him. He also thanks David Auckly, Matthias Kreck and David
Yetter for discussions.
The programs and several drafts of the arguments were developed with
the assistance of the AI systems ChatGPT (OpenAI) and Claude
(Anthropic).

\raggedbottom

\end{document}